\documentclass{amsart}
\usepackage[a4paper,margin=0.98in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\e}{\mathrm e}

\newtheorem{major}{Theorem}

\newtheorem{thm}{Theorem}
\newtheorem*{smalllem}{Lemma S}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{21 December 2026}
\title[Sharp block maxima of shifted arithmetic functions]{Sharp Block Maxima of Shifted Arithmetic Functions\\Applications to Eight Erd\H{o}s Problems}
\hypersetup{pdftitle={Sharp Block Maxima of Shifted Arithmetic Functions. Applications to Eight Erdős Problems},pdfauthor={C. M. Hong}}
\newcommand{\limprob}{\xrightarrow{\ \PP\ }}
\begin{document}
\begin{abstract}
Let $L=\log\log X$ and choose an integer $n$ uniformly in an interval of at least $X^\delta$ integers in $[X,2X)$. For $H=\lceil\log X\rceil$, among shifts $H\le j<2H$, the maximum number of distinct prime divisors of $n+j$ is $\e L-\tfrac12\log L+O_{\mathbb P}(1)$. Counting only primes above $j$ lowers this maximum by $(\e-1)\log L+O_{\mathbb P}(1)$. We prove both formulas for blocks of general logarithmic power length with the corresponding constants. Counting with multiplicity produces a transition at which the logarithmic correction disappears. A relative sieve estimate for one and two positions also gives matching orders for both directions of the large divisor-surplus tail, a transition in the moments of the largest divisor ratio and a sharp interval-length threshold for the last multiplicity violation. For example, $\max_{j\ge1}\tau(n+j)/j$ has typical scale $\log X$ but mean of order $(\log X)\log\log X$. We also study simultaneous small values and consecutive runs. The applications concern Erd\H{o}s problems 413, 452, 647, 679, 826, 889, 890 and 257. The original pointwise questions remain open here.
\end{abstract}
\maketitle

\section{A common framework}\label{setup}
Write $\Omega(m)$ for the total number of prime factors of $m$, counted with multiplicity. The inequalities
\[
 \omega(m)\le \log_2\tau(m)\le\Omega(m)
\]
follow from $2\le j+1\le2^j$ at a prime of exponent $j\ge1$. Thus a small divisor count constrains the number of distinct prime factors. Conversely, control of multiplicities bounds the divisor count. These two directions play different roles below.

Write $B=\log X$, $L=\log B$ and $\ell=\log L$, using natural logarithms. Throughout, $\mathcal I$ denotes an interval of at least $X^\delta$ integers in $[X,2X)$, with $0<\delta<1$ fixed, and $\PP_{\mathcal I}$ means uniform probability there. Unless otherwise specified $n$ is uniform on the integers in $[X,2X)$. Write $\omega$ for the number of distinct prime factors and $\tau$ for the number of positive divisors.

Here $\log_2$ always means base two. We omit nonpositive arguments in all tests, and $\sigma$ denotes either sign. All limiting assertions are for $X\to\infty$ with the displayed parameters fixed.

\subsection*{Three questions about the same shifts}
For a real function $F$ on the positive integers satisfying $\omega\le F\le\Omega$, consider the shifted values $F(n+\sigma j)$.
\begin{enumerate}
\item In a block of $B^d$ shifts, how many values exceed $vL$? For the class below the count has exponent $d-I_q(v)$ in base $B$ when this is positive. Its zero determines the typical maximum. The proof uses a search over large primes after reserving a power of one small prime.
\item What is the cost of imposing $F(n+\sigma j)\le Lg_\sigma(j/L)$ at every shift? For suitable starting shifts it is $L^2$ times the area under a rate function. Even a weighted sum of exponentials of the excess has the same leading cost. The proof constructs centres where repeated factors can be controlled simultaneously.
\item If the threshold is near the mean, how long a consecutive string of exceedances should one expect? The answer uses relative estimates for prescribed patterns at a growing number of positions.
\end{enumerate}
Theorem~\ref{sharpA} gives the second term for the three principal examples. Theorem~\ref{block} answers the first question for a wider class and Theorem~\ref{joint} answers the second. Theorem~\ref{runlaw} answers the third for $\omega$. The proof needs only the finite comparison in Section~\ref{transfer} and can be read immediately afterwards. The second result needs only the two inequalities on $F$. The first needs information about powers of primes. For instance, a prescribed high power of two can produce a large $\Omega$ at a much lower cost than the same number of distinct factors.

\paragraph{Guide to the applications.}
The main results are Theorems~\ref{sharpA}--\ref{sharpC} in Section~\ref{sharp}. They use the elementary negative association argument of Section~\ref{transfer} and the small-prime average in Lemma~S. The numbering of the problems follows Bloom~\cite{bloom}. Section~\ref{applications} treats last violations (679), linear bounds (826), barriers (413) and the divisor condition for Mersenne subsums (257). Section~\ref{runs} gives the run law (452). Section~\ref{surplus} bounds both tails of the divisor surplus (647). Section~\ref{newprimes} treats the maximum and the sum of large-prime counts (889 and 890). Section~\ref{last} asks which conclusions survive conditioning on rare events. All eight original questions lie beyond these results.

\subsection*{Classes and rates}
Call $F$ additive if $F(rs)=F(r)+F(s)$ for coprime $r,s$. Throughout the block results assume $F$ is additive and $1\le F(p^j)\le j$ for primes $p$ and integers $j\ge1$. Take $2\le q\le\infty$. We require
\begin{equation}\label{rad}
 \sum_{j\ge1}z^{F(p^j)}p^{-j}<\infty
 \quad\text{for every prime }p\text{ and }1<z<q .
\end{equation}
If $q<\infty$ assume also that for some fixed prime $p_0$ and $\beta>0$,
\begin{equation}\label{cheap}
 F(p_0^j)=\beta j+o(j),\qquad q=p_0^{1/\beta}.
\end{equation}
The \emph{logarithmic class} consists of the additive functions above satisfying $F(p^j)\le C_F\log(1+j)$ uniformly. They have $q=\infty$.
Set $h(v)=v\log v-v+1$, with $h(0)=1$, and for $v\ge1$ put
\[
 I_q(v)=h(s)+(v-s)\log q,\qquad s=\min(v,q).
\]
For $q=\infty$ the last term is defined to be zero. Equivalently
$I_q(v)=\sup_{1<z<q}(v\log z-z+1)$ by differentiation.
\begin{center}\small
\begin{tabular}{lll}
\toprule
$F(m)$ & $q$ & How repetitions enter\\\midrule
$\omega(m)$ & $\infty$ & Each prime counts once\\
$\log_2\tau(m)$ & $\infty$ & Exponent $j$ contributes $\log_2(j+1)$\\
$\Omega(m)$ & $2$ & The first limiting prime is $2$\\
$\omega(m)+\beta(\Omega(m)-\omega(m))$, $0<\beta\le1$ & $2^{1/\beta}$ & Repetitions have weight $\beta$\\
$\Omega(m)-(v_2(m)-1)_+$ & $3$ & Only odd repetitions count\\\bottomrule
\end{tabular}
\end{center}
Here $v_2$ is the exponent of two and $x_+=\max(x,0)$. A further example in the logarithmic class is $\log_r\tau_r$ for integer $r\ge2$, where $\tau_r$ counts ordered factorizations into $r$ positive factors. Indeed $\tau_r(p^j)=\binom{j+r-1}{r-1}$ lies between $r$ and $r^j$ and is polynomial in $j$.

\paragraph{Background.}
Lau \cite[Conjectures 2--4]{lau} records the formulations of problems 413, 826 and 679 used here. His shift-dependent sieve gives logarithmic prime-factor bounds and a polynomial divisor bound. We use a related sieve from \cite{max}. The block search develops methods from \cite{max,cut}, following Yu \cite{yu}. The cutoff results in \cite{cut} provide context for the transfer argument, which we prove here.

\paragraph{One position and a block.}
The scale at one position has classical precedents. The Sathe--Selberg formula \cite{sathe,selberg} gives the Poisson order for exact counts in the interior of the classical range. For $\Omega$, the change at $2L$ and the role of powers of two already occur in the global estimates of Nicolas \cite{nicolas}. For counts on sets of primes see Tudesq \cite{tud} and Ford \cite[Theorem 3 and the following remark]{ford}. In particular, on taking primes in $(j,3X]$, Ford's upper bound has reciprocal mass $L-\ell+O(1)$ for $j\asymp B^d$. Stirling at $k=vL+O(\sqrt L)$ and summation of a geometric tail give the factor $L^{1/2-v}$ of our restricted row for sampling on a full dyadic interval.

For short-interval upper bounds see Tudesq \cite{tudshort} and Tenenbaum \cite[Theorem 1]{ten}. Applying the latter with one polynomial $Q(x)=x$ on the translated interval gives, for $1\le k\le R L$ with fixed $R$,
\[
 \PP_{\mathcal I}\{\omega(n+\sigma j)=k\}
 \ll_{R,\delta} B^{-1}(L+O(1))^{k-1}/(k-1)!
 \qquad(j\le B^{d_1}).
\]
Here one may split the interval into pieces of length at most the left endpoint and use any exponent below $\delta$. At $k=vL+O(\sqrt L)$, $v>1$, summing upwards gives the one-position upper bound in the first row for $\omega$. The part above $RL$ is negligible by Shiu's bound \eqref{shiu} for $2^\omega$ on choosing $R$ sufficiently large.

Goudout \cite{g} treats the central range. His local theorem \cite[Theorem 1]{g2} gives relative asymptotics for exact counts $k\asymp L$ in almost all short intervals when the expected count grows. The dyadic location of the $\omega$ maximum is implicit in this result together with one-position upper tails. Our block argument controls the probability of at least one exceedance, including when the expectation tends to zero, uniformly in the choice of $\mathcal I$. It also gives a lower bound with arbitrarily high probability once the expected count is sufficiently large. We give the one-position proof for all rows to keep the dependence on the cutoff and on prime powers explicit.

 The Mersenne application uses the criterion of \cite{uhl} and the conditional construction of \cite{max}. We indicate explicitly when a fixed initial segment or a prime-tuples hypothesis is needed.

\section{Sharp block estimates and the transition for multiplicities}\label{sharp}

Here $O_{\PP}(1)$ denotes a tight family of errors, uniformly in the sampling intervals. Thus for each prescribed error probability a fixed bound suffices for all large $X$. Unsubscripted logarithms are natural. The results concern the size of fluctuations and do not assert a limiting distribution.

Take an integer $H$ with $B^{d_0}\le H\le B^{d_1}$ for fixed $0<d_0<d_1$. On $H\le j<2H$ consider the following three observations $Y_j$, where $m=n+\sigma j$ and $v>1$ is fixed. In the first row $F$ belongs to the logarithmic class. In the second, a subscript on $\omega$ restricts its primes.
\begin{center}
\begin{tabular}{lccc}
\toprule
$Y_j$ & $I(v)$ & $z$ & $b$ \\
\midrule
$F(m)$ & $h(v)$ & $v$ & $1/2$ \\
$\omega_{>j}(m)$ & $h(v)$ & $v$ & $v-1/2$ \\
$\Omega(m)$, $1<v<2$ & $h(v)$ & $v$ & $1/2$ \\
$\Omega(m)$, $v\ge2$ & $v\log 2-1$ & $2$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
In the last row require $d_0>(v-2)\log 2$. This leaves at least a positive power of $B$ shifts after prescribing the required power of two. The condition always holds near the typical maximum if $d_0$ is chosen close enough to $I(v)$.

\begin{major}[The size of a block exceedance]\label{sharpA}
Fix $C>0$. For $|t-vL|\le C\sqrt L$ set
\[
 N=\#\{H\le j<2H:Y_j\ge t\},\qquad
 W=H B^{-I(v)} L^{-b} z^{vL-t}.
\]
Uniformly in this range, for either sign,
\begin{equation}\label{blocksharp}
 \EE_{\mathcal I}N\asymp W,\qquad
 \PP_{\mathcal I}(N>0)\asymp\min(1,W).
\end{equation}
For every $\epsilon>0$ there are $c_\epsilon>0$ and $W_\epsilon$ such that
$\PP_{\mathcal I}(N<c_\epsilon W)<\epsilon$ whenever $W\ge W_\epsilon$ and $X$ is sufficiently large. Strict thresholds give the same estimates.
In particular if $H=\lceil B^d\rceil$ and $I(v)=d$, then
\begin{equation}\label{tight}
 \max_{H\le j<2H}Y_j=vL-\frac b{\log z}\ell+O_{\PP}(1).
\end{equation}
\end{major}

For $d=1$ the centres in \eqref{tight} are $\e L-\ell/2$ for $\omega$ and $\log_2\tau$, $\e L-(\e-1/2)\ell$ for new prime factors, and $2L/\log 2$ for $\Omega$. In particular the difference between the unrestricted and new-prime maxima is $(\e-1)\ell+O_{\PP}(1)$, without any assumption about whether their locations agree. At the multiplicity transition $d=h(2)$ the logarithmic correction already vanishes.

\subsection{A relative comparison for one or two shifts}\label{relative}
We use the fundamental lemma of the sieve in dimension at most two \cite[Corollary 6.10, p.~69, (6.80)]{fi}. Relative errors allow us to sum over rare residue patterns. Set $\rho=\delta/40$. Fix $0<\epsilon<1/10$. In a progression of at least $X^{\delta/2}$ points in the variable $n$, consider primes up to $y\le X^{1/U}$ coprime to the step, where $U=U(\epsilon,\delta)$ is sufficiently large. After imposing one compatible class modulo $D\le X^{2\rho}$ on the progression parameter, suppose that the remaining tests exclude $r_p\le2$ classes modulo $p$ of the new parameter, with $r_p<p$. The proportion of the original progression passing all tests is
\begin{equation}\label{sieveA}
 (1+\theta\epsilon)D^{-1}\prod_{p\le y}(1-r_p/p),\qquad |\theta|\le1 .
\end{equation}
Unused primes have $r_p=0$. The assertion also works directly on an interval, with extra congruences already included in $D$.

To check the hypotheses, let $N$ be the progression length. The new parameter ranges over an interval of length $N/D+O(1)$. Assign to each parameter the product of the primes at which it hits a forbidden class. For squarefree $q$ the count of products divisible by $q$ equals
\[
 \frac ND g(q)+O(qg(q)),\qquad g(q)=\prod_{p\mid q} r_p/p,
\]
by the Chinese remainder theorem. Mertens' product estimate gives
$\prod_{w\le p<z}(1-g(p))^{-1}\le (1+O(1/\log w))(\log z/\log w)^2$
for $2\le w<z$, absorbing the factor at two into the constant. Use sieve level $X^\rho$ and sifting limit just above $y$. The ratio of their logarithms is at least $\rho U/2$ for large $X$, so the fundamental lemma makes the relative main-term error smaller than $\epsilon/2$ by increasing $U$. The sum of the remainders is $\ll X^{2\rho}$, negligible against $(N/D)\prod(1-g(p))\gg X^{\delta/2-2\rho} B^{-2}$. This proves \eqref{sieveA}.

For a single integer, prescribing its exact part $d$ supported on a set of tested primes means imposing $d\mid m$ and excluding one class per tested prime on the quotient. Its model probability is $d^{-1}\prod_p(1-1/p)$. For two shifts with distinct residues at each tested prime, prescribing the sets of prime hits, without multiplicity, imposes the product of marked primes and excludes two classes at each unmarked prime. Thus \eqref{sieveA} gives relative comparison for each such pattern within the modulus budget. The comparisons can be summed over disjoint patterns. We use the lower bound only on patterns whose product is small. For the upper bound we change the cutoff if the product becomes too large. This asymmetry allows a fixed positive power of $X$ as the initial cutoff, which preserves the second term in the block maximum.

\subsection{Upper bound at one position}\label{upperA}
For a fixed initial sieve cutoff as in Section~\ref{relative}, in the first three rows and for any real $t$ we claim
\begin{equation}\label{singleA}
 \PP_{\mathcal I}(Y_j\ge t)\ll B^{v-1}L^{-b}v^{-t}+O_R(B^{-R})
\end{equation}
for every fixed $R>0$. In the last row the bound is $\ll B2^{-t}+O_R(B^{-R})$. We only use these bounds for $m$ positive and $m\le3X$; for the full counts they hold for any fixed translate satisfying these conditions. In the restricted row use primes above $j$ throughout.

Put $u_i=2^i U$, $y_i=X^{1/u_i}$, and stop at the last $i=J$ with $u_i\le\sqrt B$. Let $D_i$ be the part of $m$ on the tested primes up to $y_i$. In the last row $D_i$ includes the full power of two dividing $m$. First consider a fixed cutoff, writing $y=y_i$. For independent geometric exponents with probabilities $(1-1/p)p^{-k}$ let $d$ be their product of prime powers and $Y(d)$ the corresponding score. For fixed $A\ge0$ put $\alpha=A/\log y$. In the first three rows
\begin{equation}\label{tiltA}
 \EE_{\rm mod}\big[d^\alpha {\bf1}_{Y(d)\ge x}\big]
 \ll_A B^{v-1} L^{-b}v^{-x}.
\end{equation}
Here and below constants may also depend on the fixed parameters. To prove this, tilt the product law by $d^\alpha v^{Y(d)}$. Its normalising factor is at most
\[
 C_A\exp\left((v-1)\sum_{p\ {\rm tested}}1/p\right)
 \ll_A B^{v-1} L^{1/2-b}.
\]
Indeed $\sum_{p\le y}(p^\alpha-1)/p=O_A(1)$ by partial summation or $p^\alpha-1\le A\e^A\log p/\log y$. Higher powers have bounded total cost by the logarithmic growth assumption, or by $v<2$ for $\Omega$, since $\alpha=o(1)$. In the restricted row $\log\log j=\log L+O(1)$. The retained reciprocal mass is $\gg L$ since $\log y\ge\sqrt B$.

Under this tilt every half-open unit interval for $Y(d)$ has probability $O_A(L^{-1/2})$. For clarity, choose independently at each prime whether its exponent is in $\{0,1\}$. The chance it is outside this set is $O_A(p^{-3/2})$ for sufficiently large primes. The expected lost reciprocal mass is bounded, so except with probability $O(1/L)$ the remaining reciprocal mass is $\gg L$. Condition on these choices and on all exponents above one. The remaining scores are independent Bernoulli variables with odds $vp^{\alpha-1}$ and variance sum $\gg_A L$. Fourier inversion bounds their largest atom by
$\int_{-1/2}^{1/2}\exp(-c_A L\sin^2(\pi t))\,dt\ll_A L^{-1/2}$.
Summing unit half-open intervals above $x$ with weights $v^{-x-r}$, $r\ge0$, proves \eqref{tiltA}.

For $\Omega$ in the last row first discard $v_2(m)>C_R L$, at cost $O_R(B^{-R})$ by division, taking $C_R$ large. On the retained exponents the weight $2^{\alpha\nu_2}$ is bounded. Given the odd part with score $s$, summing the geometric probabilities of exponents at least $x-s$ costs at most $2^{s-x}$. The odd Euler product at tilt two is $O_A(B)$ since it starts at three. Thus the substitute for \eqref{tiltA} on the retained range is $O_A(B2^{-x})$.

It remains to justify using these model bounds when $D_0$ exceeds the sieve budget. Take the first $i$ with $D_i\le X^\rho$. Primes above $y_i$ contribute at most $2u_i$ to the score. For $i=0$ apply \eqref{sieveA} and \eqref{tiltA} with $A=0$ and $x=t-2U$. For $i>0$ there are two cases.
\begin{itemize}
\item If $D_i>X^{\rho/2}$, apply the same bounds with $x=t-2u_i$ and insert the majorant $D_i^\alpha\exp(-A\rho u_i/2)$.
\item Otherwise $D_{i-1}/D_i>X^{\rho/2}$. Successive prime factors from $(y_i,y_i^2]$, with repetitions, yield a divisor $e$ between $X^{\rho/2}$ and $X^\rho$ if $U$ is large. For each such $e$, impose $e\mid m$ along with the exact part $D_i$. The modulus is at most $X^{2\rho}$, and the additional model cost summed over $e$ is
\[
 \sum_e 1/e\le\e^{-A\rho u_i/2}
 \prod_{y_i<p\le y_i^2}(1-p^{\alpha-1})^{-1}\ll_A\e^{-A\rho u_i/2}.
\]
\end{itemize}
Choose $A$ with $A\rho/2>2\log z+1$. The resulting geometric losses absorb $z^{2u_i}$. If no such $i$ exists, $D_J$ has a divisor between $X^{\rho/2}$ and $X^\rho$ supported below $y_J$. The same reciprocal sum, now over primes up to $y_J$ with $A=1$, is $\ll B\exp(-\rho u_J/2)$, smaller than every $B^{-R}$. Counting multiples costs at most twice the reciprocal sum. This proves \eqref{singleA} and the last-row variant.

\subsection{A small-prime average on a progression}
\begin{smalllem}[Capped small-prime counts]
Let $u>1$ be fixed, $Z\to\infty$, $Z^2=o(H)$, and let $a+bk$ run over $H$ consecutive indices $k$. Count either all primes up to $Z$ or only the odd ones, requiring $b$ coprime to every counted prime. If $K$ is an integer with $K/\log\log Z\to\infty$ and $b_k$ is the smaller of $K$ and the number of counted primes dividing $a+bk$, then uniformly in $a,b$,
\[
 \sum_k u^{b_k}\gg_u H(\log Z)^{u-1}.
\]
\end{smalllem}
\begin{proof}
Use squarefree $d$ supported on counted primes up to $Z^\eta$, with a small fixed $\eta>0$. Give $d$ weight $(u-1)^{\omega(d)}/d$. The total weight is $\asymp_{u,\eta}(\log Z)^{u-1}$ by Mertens. After normalisation the means of $\log d$ and $\omega(d)$ are respectively at most $(u-1)(\eta\log Z+O(1))$ and $O_u(\log\log Z)$. Thus $d\le Z$ and $\omega(d)\le K/2$ retain at least half the weight for sufficiently small $\eta$ and large $Z$.

For each retained $d$ there are $H/d+O(1)$ indices with $d\mid a+bk$. On these indices the mean number of further counted prime divisors is at most
\[
 \sum_{\substack{p\le Z\ {\rm counted}\\p\nmid d}}(1/p+O(d/H))
 \ll \log\log Z+Z^2/H=o(K).
\]
Consequently at least half these indices have total count at most $K$. Give each such incidence weight $(u-1)^{\omega(d)}$. At any index receiving weight the full binomial expansion is $u^{b_k}$, so the assigned weight is bounded by it. Summing first over $d$ proves the assertion.
\end{proof}

\subsection{Constructing enough witnesses}\label{witnessA}
We give details that also allow several disjoint blocks in the same search. Condition on $n$ modulo the product of primes up to $Z=B^\zeta$, for small fixed $\zeta>0$, including an additional power of two as specified below. All progressions still have at least $X^{\delta/2}$ points, since $\zeta<1$ and the extra power has logarithm $O(L)$. Write $H_{\max}$ for the largest block parameter, at most $B^{d_1}$. Search only primes
\[
 4H_{\max}<p\le y=X^{1/U},\qquad
 \mu=\sum 1/p=L-\ell+O_U(1).
\]
For distinct positions the hit residues are distinct. The model uses independent prime residues. At a position requiring exactly $r=vL+O(\sqrt L)$ hits, the probability is
\begin{equation}\label{localA}
 (1+o(1))\e^{-\mu}\mu^r/r!\asymp
 L^{-1/2} B^{-h(v)} L^{1-v}v^{vL-r}.
\end{equation}
The first comparison follows by factoring out the empty probability and drawing $r$ primes with weights proportional to $1/(p-1)$. The collision probability is $O(r^2/(H_{\max}\mu))$. The second follows from Stirling, with bounded Taylor remainder $O((r-vL)^2/L+\ell^2/L)$. The same estimates hold for at least $r$ hits by the ratio of successive elementary symmetric sums, bounded by $(\mu+o(1))/(r+1)$ at and above $r$.

For a position with threshold $r$, count only witnesses with at least $r$ hits for which the product of all hit primes is at most $X^\rho$. The restriction loses at most an $\epsilon$ fraction in the model, on increasing $U$. Indeed, given exactly $k$ hits the conditional probability of including a specified prime is at most
\[
 \frac{k}{(p-1)(\mu-o(1))}
\]
for $k\le 2(v+1)L$: multiply the symmetric sum of degree $k-1$ by the minimum weight left outside any such subset and count each $k$-set $k$ times. The removed weight is $O_v(L/H_{\max})=o(1)$. The larger counts have exponentially small relative mass by the ratio estimate. Hence the conditional mean log product in the indicated range is $O_v(\log y)$ by Mertens, and Markov applies. The constants in this loss bound are independent of fixed $U$ for sufficiently large $X$. We fix the desired error before fixing $U$ and then let $X$ grow.

Here $v$ in \eqref{localA} is the target hit density, so it is replaced by two in the last row of the table. Let $S$ count these restricted witnesses and $\Lambda$ be the sum of the unrestricted model success probabilities. Applying \eqref{sieveA} to singletons and pairs gives
\begin{equation}\label{paleyA}
 (1-2\epsilon)\Lambda\le\EE S\le(1+\epsilon)\Lambda,\qquad
 \EE S(S-1)\le(1+\epsilon)\Lambda^2.
\end{equation}
Indeed, a pair uses a product at most $X^{2\rho}$. After the model comparison remove the two product restrictions for the upper estimate. Unrestricted successes are negatively associated, as proved in Section~\ref{transfer}. Thus Cauchy--Schwarz gives a lower bound
$(1-2\epsilon)^2\Lambda/((1+\epsilon)(1+\Lambda))$ for the chance of at least one witness. The variance is $O(\Lambda+\epsilon\Lambda^2)$, with an absolute constant.

For new prime factors use $r=\lceil t\rceil$ at every position, giving $\Lambda\gg W$ directly. In the first and third rows let $b_j$ count primes $p\le Z$ in $m$, capped at $\lfloor\sqrt L\rfloor$. Take $r_j=\lceil t\rceil-b_j$. Uniformly over the progression,
\begin{equation}\label{smallA}
 \sum_{H\le j<2H} v^{b_j}\gg H L^{v-1}.
\end{equation}
Apply Lemma~S with $K=\lfloor\sqrt L\rfloor$ and $2\zeta<d_0$, so $\log\log Z=O(\log L)=o(K)$. Combining \eqref{localA} and \eqref{smallA} again gives $\Lambda\gg W$.

For the last row put $a_0=\max(0,\lceil t-2L\rceil)$ and prescribe each exact valuation $a_0\le a<a_0+\lfloor\sqrt L\rfloor$ in turn. Include $2^{a_0+\lfloor\sqrt L\rfloor}$ in the conditioning modulus by taking the least common multiple. Within the block each valuation occurs on an arithmetic progression of shifts of step $2^{a+1}$ and length $\asymp H/2^{a+1}$. This length exceeds a fixed positive power of $B$ by the restriction on $d_0$. Use only odd primes for $b_j$, choose $\zeta$ small enough for all these lengths, and require $r_j=\lceil t\rceil-a-b_j=2L+O(\sqrt L)$ hits. Lemma~S gives \eqref{smallA} with $v=2$ on each such progression because the step is invertible at every odd prime. Thus each valuation supplies at least a constant times
\[
 H 2^{-a} L\cdot L^{-3/2} B^{-h(2)}2^{2L-t+a}
 = H L^{-1/2}B\,2^{-t}
\]
to $\Lambda$. The $\asymp\sqrt L$ disjoint valuations cancel the factor $L^{-1/2}$. This also explains why the equality case $v=2$ belongs to the last row.

\begin{proof}[Conclusion of Theorem~\ref{sharpA}]
Summing \eqref{singleA} or its variant gives $\EE N\ll W$ by taking $R$ sufficiently large. The witness estimates hold uniformly on every progression and $N\ge S$. Fixing a small $\epsilon$ proves \eqref{blocksharp}. For the high-probability assertion first choose the comparison error small in \eqref{paleyA} and then take $W$ sufficiently large, as $\Lambda\gg_\epsilon W$. Chebyshev and averaging finish this step. At $t=vL-(b/\log z)\ell+x$ with $I(v)=d$ the parameter is $\asymp z^{-x}$. Letting $x$ be a large positive or negative constant gives \eqref{tight}.
\end{proof}

\subsection{Last crossings and the length of the sampling interval}

\begin{major}[A sharp last-crossing scale]\label{sharpB}
Use $F$ from the logarithmic class or take $F=\Omega$. For fixed $a>0$, with $a\log 2>1$ in the latter case, let $T$ be the last $j$ for which $F(n+\sigma j)>a\log j+c$, with fixed $c$ and fallback value one. Let $D$ solve $I(aD)=D$ with $aD>1$ in the corresponding row of Theorem~\ref{sharpA}. Use $z,b$ from that row at $v=aD$. Put $\gamma=a\log z-1>0$. Then
\begin{equation}\label{lastsharp}
 \log T=DL-\frac b\gamma\ell+O_{\PP}(1).
\end{equation}
For the logarithmic class this holds on every $\mathcal I$. For $\Omega$ it holds on every $\mathcal I$ if $\delta>1/(a\log 2)$. For $c=0$ this strict condition is sharp for uniformity, for either sign.
\end{major}
\begin{proof}
The root calculation is given in Corollary~\ref{linear} below. In particular $v-1=D\gamma$ in the curved case and $1=D\gamma$ in the linear case. For $K=B^D L^{-b/\gamma}\e^x$ use the block starting at $H=\lceil K\rceil$ with threshold $a\log(2H)+c+1$. Then $W\asymp\e^{-\gamma x}$, and the restriction in the last row holds since $D-(v-2)\log 2=h(2)>0$ there. This proves the lower side as $x$ tends to $-\infty$, after taking the large-$X$ limit. For the upper side sum \eqref{singleA} and its last-row analogue over $K\le j\le B^P$ for a sufficiently large fixed $P$. Taking $R>P+1$ gives $O(\e^{-\gamma x})+o(1)$ by the same identity and summation of $j^{-a\log z}$.

We detail the remote shifts. We use Shiu's inequality at modulus one \cite{shiu,wr}: for a nonnegative multiplicative $f$ with $f(p^i)\le C^i$ and $f(m)\ll_\eta m^\eta$ for every $\eta>0$, its mean on intervals of length at least $X^\delta$ and upper endpoint comparable to $X$ is
\begin{equation}\label{shiu}
 \ll_{f,\delta} B^{-1}\exp\left(\sum_{p\le3X}f(p)/p\right).
\end{equation}
Here the upper endpoint is at most $3X$ and one can use an exponent smaller than $\min(\delta,1/2)$ in Shiu's theorem. For the logarithmic class $z^{F(m)}$ satisfies these growth bounds by its prime-power estimate, absorbing the finitely many small primes into a constant. The same growth bound makes $j>X^{\delta/2}$ impossible for large $X$, since $n+\sigma j\le2X+j$. The remaining sum from $B^P$ is $O(B^{z-1-P\gamma})$.

For $\Omega$ put $A=a\log 2>1$ and $Y=|\mathcal I|$. Every violation has $j\ll X^{1/A}$, since $2^\Omega\le m$ and $m\le 2X+j$. Thus all relevant $m$ lie in an enlarged interval of length at most $2Y$ for large $X$. Take $1<w<2$ with $a\log w>1$, and $0<\eta<\delta-1/A$. Write $m=dr$ with $d$ the full part on primes up to a sufficiently large fixed $P_0$. There are $B^{O_{P_0}(1)}$ possible $d$. Those with $d>YX^{-\eta}$ give $O(X^\eta B^{O_{P_0}(1)})$ values of $m$, each accounting for $O(X^{1/A})$ possible centres. The resulting proportion tends to zero.

For each $d\le YX^{-\eta}$ the possible $r$ lie in an interval of length $\asymp Y/d\gg X^\eta$ after enlarging to length $2Y/d$ up to rounding. On this interval the sum of $w^{\Omega(r)}$ over $r$ with no prime up to $P_0$ is $\ll (Y/d)B^{O(1)}$. Indeed, separate the $O_\eta(1)$ prime factors above $X^{\eta/4}$. Group the remaining factors greedily into at most $b_0=\lceil 8/\eta\rceil+2$ products up to $X^{\eta/2}$. The largest group by factor count gives
\[
 w^{\Omega(r)}\ll_{w,\eta}
 \sum_{e\mid r,\ e\le X^{\eta/2}} w^{b_0\Omega(e)}.
\]
All contributing $e$ have primes above $P_0>2w^{b_0}$. Counting multiples and using the Euler product proves the assertion. Summing over $d$ costs the finite factor $\prod_{p\le P_0}(1-w/p)^{-1}$. Each such $m$ accounts for at most $\ll w^{\Omega(m)}\sum_{j>B^P}j^{-a\log w}$ violations. Division by $Y$ gives $o(1)$ for large $P$.

Finally take $X=3\cdot2^{l-2}$ and $m=2^l$. On the appropriate side of $m$ take the $\lceil X^\delta\rceil$ consecutive centres with distances starting at $\lceil c_1 X^{1/A}\rceil$, where $0<c_1<(4/3)^{1/A}-1$. If $\delta\le1/A$, every such distance is below $m^{1/A}$ for large $l$. Hence every centre violates the strict test at a shift $\gg X^{1/A}$, proving the asserted failure of uniformity.
\end{proof}

\subsection{The largest divisor ratio and its moments}

\begin{major}[Two tail regimes and a moment transition]\label{sharpC}
For an integer $r\ge2$ write $M_r=\max_{j\ge1}\tau_r(n+\sigma j)/j$. Uniformly on $\mathcal I$ and for fixed $C>0$,
\begin{equation}\label{recipC}
 \PP_{\mathcal I}(M_r>tB^{r-1})\asymp_{r,\delta,C}1/t
 \qquad(1\le t\le B^{h(r)}\e^{C\sqrt L}).
\end{equation}
For fixed $s>r\log r$, with $v=s/\log r$,
\begin{equation}\label{farC}
 \PP_{\mathcal I}(M_r>B^s)\asymp_{r,\delta,s} B^{-h(v)}L^{-1/2}.
\end{equation}
Moreover $\log M_r=(r-1)L+O_{\PP}(1)$, and for every fixed $p>0$,
\begin{equation}\label{momentC}
 \EE_{\mathcal I} M_r^p\asymp_{r,\delta,p}
 \begin{cases}
 B^{p(r-1)},&0<p<1,\\
 B^{r-1}L,&p=1,\\
 B^{r^p-1},&p>1 .
 \end{cases}
\end{equation}
\end{major}
Sun \cite{sun} studies the average of $\tau_r$ over intervals of length $B^{h(r)}\exp(A\sqrt L)$ with bounded $A$. For almost all dyadic starting points the limiting fraction of the long average is $\Phi(A/(\sqrt r\log r))$, where $\Phi$ is the standard normal distribution function. In \eqref{recipC} the same scale enters through the distances $j$ near $B^{h(r)}/t$ up to factors $\exp(O(\sqrt L))$. At those distances the required divisor count $jtB^{r-1}$ is near $B^{r\log r}$ on this logarithmic scale. Varying $t$ moves the relevant distances and gives the reciprocal tail for a maximum.

For $r=2$ the typical scale is $\log X$ and the mean has order $(\log X)\log\log X$. In particular the ratio to its mean tends to zero in probability. The change at $p=1$ is visible even in the order of magnitude. The extra logarithm comes from a range of levels, each contributing a comparable amount to the integral over a doubling interval.

\begin{proof}
For the upper bound in \eqref{recipC}, valid for all $t\ge1$, shifts above $X^{\delta/2}$ are impossible by $\tau_r(m)\ll_{r,\epsilon}m^\epsilon$. Each $m$ in the enlarged interval contributes at most $\tau_r(m)/(tB^{r-1})$ shifts. Apply \eqref{shiu} to $\tau_r$ on the enlarged interval.

For the lower bound take disjoint blocks starting at
\[
 H_i=2^i\max(1,\lceil B^{h(r)}/t\rceil),\qquad
 \lceil\sqrt L\rceil\le i<2\lceil\sqrt L\rceil.
\]
In the first row of Theorem~\ref{sharpA} take $F=\log_r\tau_r$, $v=r$ and thresholds $t_i=\log_r(2H_i t B^{r-1})=rL+O_{r,C}(\sqrt L)$. Each success suffices. The parameter of each block is exactly
\[
 H_i B^{-h(r)}L^{-1/2}r^{rL-t_i}=1/(2t\sqrt L).
\]
Use the construction of Section~\ref{witnessA} with the following adjustment, since the blocks may now be smaller than any fixed power of $B$. Write $H_0'$ and $H_1'$ for the smallest and largest block parameters. Put $D=\log H_1'$. Then $\sqrt L\ll D\ll_r L$, and $\log H_0'\ge D/2$. Take $Z=(H_0')^\zeta$ for a small fixed $\zeta>0$ with $Z\le B^{1/2}$ and $Z^2=o(H_0')$. The reciprocal mass above $4H_1'$ through $X^{1/U}$ is $L-\log D+O_U(1)$. In \eqref{localA} this replaces the factor $L^{1-r}$ by $D^{1-r}$, with the same bounded Taylor remainder. The collision estimate still tends to zero. Lemma~S gives the factor $(\log Z)^{r-1}\asymp D^{r-1}$ in the lower bound, since $\log\log Z=O(\log L)$, so these factors cancel. The progression and prime range are common to all blocks. Thus $\Lambda\gg_\epsilon 1/t$, and \eqref{paleyA} holds for the union since all positions are distinct. This proves the lower bound. The same construction applies for any fixed $0<t<1$ with constants independent of $t$ once $X$ is sufficiently large depending on $t$. Taking the comparison error small and then $t$ small gives the lower side of tightness.

For \eqref{farC} put $w=\log_r v>1$. The upper bound follows by summing \eqref{singleA} up to $B^P$ with threshold $vL+\log_r j$, since $\sum j^{-w}<\infty$. Use $R>P+h(v)+1$. Larger shifts up to $X^{\delta/2}$ cost $O(B^{v-1-sw+P(1-w)})$ by \eqref{shiu} applied to $\tau_r^w$, negligible for sufficiently large $P$. For the lower bound take $j=1$ alone. Count exactly $k=\lfloor vL\rfloor+1$ distinct prime hits between a fixed large $P_0$ and $X^{1/U}$. Their model mean is $L+O_{P_0,U}(1)$. The collision probability in the symmetric-sum argument is $O_v(1/P_0)$, so the probability is $\gg B^{-h(v)}L^{-1/2}$ by Stirling. Choose $P_0$ so large that removing $k$ primes leaves weight at least half the total, since each weight is at most $1/(P_0-1)$. The conditional log-product bound of Section~\ref{witnessA} then applies with a constant factor. Choose $U$ sufficiently large and transfer the restricted patterns by \eqref{sieveA}. These hits imply $\tau_r(n+\sigma)>B^s$.

For $p>1$ one has $\EE M_r^p\ll B^{r^p-1}$ by summing \eqref{shiu} for $\tau_r^p$ with weights $j^{-p}$ up to $X^{\delta/2}$. Beyond that range the ratios are less than one. The shift $j=1$ gives the reverse estimate: $\tau_r(m)^p\ge(r^p)^{\omega(m)}$. Expand the right side over squarefree divisors with weights $(r^p-1)^{\omega(d)}$. Restrict to primes below $X^\xi$ for small fixed $\xi>0$. The sum of reciprocal weights is $\asymp B^{r^p-1}$, and the weighted mean of $\log d$ is at most $(r^p-1)(\xi B+O(1))$ by Mertens. Choosing $\xi$ sufficiently small retains at least half the weight for $d\le X^{\delta/2}$, where counting multiples gives the claim.

For $0<p<1$ integrate the reciprocal upper bound and use \eqref{recipC} at $t=1$ for the lower bound. At $p=1$ integrating \eqref{recipC} up to $B^{h(r)}$ gives the lower bound. For the upper bound integrate the reciprocal majorant up to $M_r=B^{r^2}$ and use $\EE M_r^2/B^{r^2}\ll B^{-1}$ for the rest.
\end{proof}

\section{Transferring a search over shifts}\label{transfer}
The finite comparison and the negative-association argument below follow the method of Yu for problems 1203 and 647 \cite{yu}, \cite[proof of Theorem 1, transfer estimate]{yu647b}. We give the details for varying thresholds, selected shifts and sampling on a progression.

Take a block $H\le k\le2H$ with integer $H$, $\log H=L^{O(1)}$, $2H<X$. Choose any subset $\mathcal K$ of this block before the search. We may work on any arithmetic progression of at least $X^\delta$ points in $[X,2X)$ whose step is coprime to the tested primes. Write $\mathcal I$ for the sample also in this section. Initially take
\[
 4H<p\le y=\exp(B^\lambda),\qquad 0<\lambda<1.
\]
For each prime a hit at $k$ means $p\mid n+\sigma k$. In the model choose independent uniform residues for $n$ at distinct primes. The mean number of hits at one shift is $\mu=\sum_{4H<p\le y}1/p=\lambda L+O(\log L)$ by Mertens. Restrict to $k\in\mathcal K$. Call a shift successful if it has at least $t$ hits, where $t$ is an integer. Let $S$ count successes and $\Lambda=\EE_{\rm model}S$.

\begin{lem}[Lower tail of a search]\label{search}
If $0<a<1-\lambda$ and $\Lambda\ge B^{a+\xi}$ for some fixed $\xi>0$, then
\[
 \PP_{\mathcal I}(S\le\Lambda/8)\le\exp(-B^a)
\]
for all sufficiently large $X$. The same assertion holds for individual integer thresholds $t_k$.
\end{lem}
\begin{proof}
For any $m$ selected shifts and integer $R\ge1$, the probability of any event determined by their marks differs from the model by at most
\[
 2(1+3^R)(m\mu)^R/R!+(10my)^R/|\mathcal I|.
\]
Indeed, write the event indicator as a function $f(E)$ of the observed mark set $E$ and expand it as $\sum_{C\subseteq E}a_C$ by subset inversion, so $|a_C|\le2^{|C|}$. Truncate before degree $R$. The error is at most $(1+3^R)\binom{|E|}R$, by counting smaller subsets inside subsets of size $R$. The number of possible marks is at most $my$. Each compatible collection of marks imposes a single congruence by the Chinese remainder theorem and has probability error at most $1/|\mathcal I|$. Incompatible collections have zero probability in both laws. The model expectation of $\binom{|E|}R$ is at most $(m\mu)^R/R!$ by expansion over distinct primes. Summing the rounding errors in the retained terms and the remainder gives the display.

At one prime at most one shift is hit. Increasing functions of disjoint groups of its hit indicators have nonpositive covariance, since after subtraction of their values at zero they are nonnegative with zero product. This property passes to independent unions by conditioning, and to decreasing functions by negation. Applying it successively to nonnegative factors of the same monotonicity gives, for $0\le z\le1$,
\[
 \EE_{\rm model}(1-z)^S\le\e^{-z\Lambda},\qquad
 \EE_{\rm model}\binom Sm\le\Lambda^m/m!.
\]
Take $0<3\eta<\min(\xi,1-\lambda-a)$, $z=B^{a+\eta}/\Lambda$, $m$ the next even integer at or above $B^{a+2\eta}$, and $R=\lceil B^{a+3\eta}\rceil$. The even Bonferroni sum $\sum_{i=0}^m(-z)^i\binom Si$ majorizes $\mathbf{1}_{S=0}$ and exceeds $(1-z)^S$ by at most $z^m\binom Sm$ using the preceding odd sum. Its model expectation is at most $\exp(-B^{a+\eta})+(B^{a+\eta})^m/m!$. Each monomial involves at most $m$ shifts. Its transfer error is at most $\e^{-R}$ eventually, since $m\mu=o(R)$ and $R\log(10my)=o(B)$. The sum of absolute coefficients is at most $(2H+2)^{m+1}=\exp(o(R))$. To treat small positive $S$, note $z=o(1)$, so $(1-z)^S\ge\exp(-z\Lambda/4)$ for $S\le\Lambda/8$. Divide the expectation bound by this lower bound.
\end{proof}
The finite estimate above for $m$ shifts applies to any prime range with distinct residues at each prime, using its actual upper endpoint and reciprocal mass. We will also use it for shorter lists without the thinning step.
\par\medskip\noindent\textbf{One-shift estimate.}
In the applications $t=L^{O(1)}$ and $t^2/(H\mu)=o(1)$. Factoring out the probability of zero hits and using $1/(p-1)\ge1/p$ gives
\[
 \Lambda\ge(1-o(1))|\mathcal K|\e^{-\mu}\mu^t/t!.
\]
Indeed $\sum_{p>4H}p^{-2}=O(1/H)$, and in $t$ independent draws with weights $1/(p\mu)$ the probability of a collision is $O(t^2/(H\mu))$.

\section{Large values, last violations and phase transitions}\label{spec}

\begin{lem}[Exponential moments]\label{mom}
For $F$ satisfying \eqref{rad} and fixed $1<z<q$,
\[
 \frac1X\sum_{m\le3X}z^{F(m)}\ll_{F,z} B^{z-1}.
\]
In the logarithmic class, uniformly for $2\le z\le B$,
\[
 \log\left(\frac1X\sum_{m\le3X}z^{F(m)}\right)
 \le (z-1)L+O_F(z(1+\log\log(3z))).
\]
\end{lem}
\begin{proof}
Majorise $z^{F(m)}$ by a divisor sum with multiplicative coefficients $z-1$ at $p$ and $z^{F(p^j)}$ at $p^j$ for $j\ge2$. This works even without monotonicity. Summing over multiples bounds the mean by three times the Euler product of the local sums with reciprocal weights. At $p>2z$ all powers beyond the first contribute $O(z^2/p^2)$, of total size $O(z)$ in the logarithm. Use Mertens' estimate for the first powers. For fixed $z$ the remaining primes are covered by \eqref{rad}. For variable $z$ in the logarithmic class, bound each remaining local sum by
\[
 1+\sum_{j\ge1}(1+j)^{C_F\log z}2^{-j}.
\]
Its logarithm is $O_F(\log z\,(1+\log\log(3z)))$ by maximising $(1+j)^{C_F\log z}2^{-j/2}$ and summing the remaining geometric series. There are $O(z/\log z)$ such primes.
\end{proof}

\begin{thm}[Counts in a block]\label{block}
Assume \eqref{rad} and, if $q$ is finite, \eqref{cheap}. Let $d>0$, $v>1$, $H=\lceil B^d\rceil$ and
\[
 N_\sigma=\#\{H\le k<2H:F(n+\sigma k)\ge vL\}.
\]
If $d>I_q(v)$, then for both signs simultaneously,
$N_\sigma=B^{d-I_q(v)+o(1)}$ in probability. More precisely, the probability of $N_\sigma<B^{d-I_q(v)-\varepsilon}$ is at most $\exp(-B^\xi)$ on every $\mathcal I$ for some $\xi>0$ depending on the fixed parameters and $\varepsilon>0$. If $d<I_q(v)$ then $N_\sigma=0$ with probability tending to one on the full dyadic interval. Consequently the block maximum divided by $L$ tends in probability to the unique $v_d>1$ with $I_q(v_d)=d$.
\end{thm}
\begin{proof}
Lemma~\ref{mom} and Markov give
$\EE N_\sigma\ll_{F,z} B^{d+z-1-v\log z}$ for each fixed $1<z<q$. Take $z$ approaching the supremum in the formula for $I_q$, fixing it before passing to the limit. This proves both upper assertions.

For the lower bound use $\mathcal I$ and set $s=\min(v,q)$. If $v\le q$, take the whole block and require $\lceil vL\rceil$ hits at primes from Section~\ref{transfer}. If $v>q$, take
\[
 b=\lfloor (v-q)L/\beta\rfloor
\]
and condition on $n\bmod p_0^{b+1}$. Keep only shifts with $v_{p_0}(n+\sigma k)=b$. Their number is
\[
 (1-1/p_0)H p_0^{-b}+O(1)
  =B^{d-(v-q)\log q+o(1)}.
\]
Here $B^{d-(v-q)\log q+o(1)}$ grows because the exponent is positive by the strict hypothesis on $d$. Require $\lceil vL-F(p_0^b)\rceil$ large-prime hits. In either case the threshold is $sL+o(L)$ and success suffices by additivity. The progression has at least $X^{\delta/2}$ points for large $X$. The one-shift estimate and Stirling give
\[
 \log\Lambda\ge
 \big(d-(v-s)\log q-\lambda h(s/\lambda)+o(1)\big)L.
\]
Here $(v-s)\log q$ is interpreted as zero when $q=\infty$. Choose $\lambda<1$ so close to one that the coefficient exceeds $d-I_q(v)-\varepsilon/2$ and is positive. Lemma~\ref{search} then gives the stated bound on each progression. Averaging proves the result. The assertion for maxima follows by bracketing $v_d$ from both sides.
\end{proof}

\begin{cor}[Last logarithmic crossing]\label{linear}
For fixed $a>0$ with $a\log q>1$ (automatic for infinite $q$) and $b\in\mathbb R$, define $T_\sigma$ as the last $k\ge1$ with $F(n+\sigma k)>a\log k+b$, using $1$ if the set is empty. Then
\[
 \frac{\log T_\sigma}{L}\limprob
 D(a,q)=\inf_{\substack{1<z<q\\a\log z>1}}\frac{z-1}{a\log z-1}.
\]
For finite $q$ with $h(q)/q\le1/a$ this is $(q-1)/(a\log q-1)$. Otherwise it is $v/a$ where $v>1$ solves $h(v)/v=1/a$.
\end{cor}
\begin{proof}
For $d>D(a,q)$ choose a fixed $z$ making $z-1+d(1-a\log z)<0$. Summing the moment bound from $B^d$ to $X$ gives $O_{F,z,b}(B^{z-1+d(1-a\log z)})$. For $k>X$ use $F(m)\le(\log m)/\log z+O_{F,z}(1)$: at primes $p\ge z$ this follows from $F(p^j)\le j$, and at the finitely many smaller primes from \eqref{rad}. Since $m\le3k$, these shifts are eventually impossible. The derivative in the infimum has the sign of $h(z)/z-1/a$, giving the formula. Equivalently $I_q(aD)=D$ with $aD>1$. For $d<D$ sufficiently close to $D$, $I_q(ad)<d$ since $I_q(v)/v$ is strictly increasing for $v>1$. Take $v>ad$ close enough to preserve this inequality. Theorem~\ref{block} gives the lower bound even on $\mathcal I$, with exception probability $\le\exp(-B^\xi)$ for some $\xi>0$. The same proof permits a non-strict threshold.
\end{proof}

For example, in the interpolating family of Section~\ref{setup} the linear part of the rate begins at $2^{1/\beta}$. In the odd-repetitions example it begins at $3$. Thus the transition is determined by the cheapest source of repeated factors, measured in logarithmic probability per unit of $F$.

\begin{cor}[A penalised maximum]\label{optim}
Under the assumptions of Theorem~\ref{block}, fix $a>0$ with $a\log q>1$. Then for each sign
\[
 \frac1L\max_{k\ge1}\{F(n+\sigma k)-a\log k\}
 \limprob a(\e^{1/a}-1).
\]
For every fixed $\varepsilon>0$ the lower deviation by $\varepsilon$ has probability at most $\exp(-B^\xi)$ on $\mathcal I$ for some $\xi>0$.
\end{cor}
\begin{proof}
For $u=\e^{1/a}<q$ the maximum of $v-aI_q(v)$ over $v\ge1$ occurs at $u$ and equals $a(u-1)$. Take $v=u$ and $d$ slightly above $h(u)$ in Theorem~\ref{block} to get the lower estimate. For $x>a(u-1)$ choose $z$ slightly above $u$ but below $q$ with $z-1-x\log z<0$. The upper probability for $k\le X$ is at most
\[
 O_{F,z}(B^{z-1-x\log z})\sum_{k\ge1} k^{-a\log z}=o(1)
\]
by Lemma~\ref{mom}. Larger shifts are excluded as in Corollary~\ref{linear}.
\end{proof}

\subsection{A longer search}
\begin{thm}\label{moving}
For $F$ in the logarithmic class and fixed $A>1$, put $r=A/(A-1)$ and $D_\lambda=(\e\lambda L\ell/(A-1))^r$. Let $J_\sigma$ be the last $k\ge3$ satisfying
\[
 F(n+\sigma k)\ge A\frac{\log k}{\log\log k},
\]
or $1$ if none exists. For both signs simultaneously $\log J_\sigma/D_1\limprob1$. More precisely, write $d_*$ for the large root of $d_*^{1/r}=(\e L/A)\log d_*$ and
$E_L=(\log L)/L+L\log d_*/d_*$. Then
\[
 \PP\big(|\log J_\sigma-d_*|>C_{A,F}d_*E_L\big)=o(1)
\]
for a suitable constant. On each $\mathcal I$, for fixed $0<a,c<1$,
$\PP_{\mathcal I}(\log J_\sigma\le cD_{1-a})\le\exp(-B^a)$ for large $X$. All conclusions also hold with strict violations.
\end{thm}
\begin{proof}
For $m\le3k$ put $Y=\log k/(\log\log k)^3$. Primes at most $Y$ contribute $O_F(Y\log\log k)$ to $F(m)$, all others at most $\log(3k)/\log Y$. Thus $F(m)\le(1+o(1))\log k/\log\log k$. This disposes of $k>X$.
For $k\le X$ group shifts by integers $d\le\log k<d+1$. Put $t=Ad/\log d$ and $z=t/L$. For $d\ge D_1/2$ through $B$ we have $2\le z\le B$ eventually. By Lemma~\ref{mom}, the logarithm of the union estimate on this block is at most
\[
 O(1)+d-t\log(t/(\e L))+O_F(t\log L/L)
 =O(1)+\frac{Ad}{\log d}\left(b(d)+O_F(\log L/L)\right),
\]
where $b(d)=\log\frac{\e L\log d}{A}-\frac{\log d}{r}$. For fixed $c'>1$, $b(c'D_1)\to-(\log c')/r$ and $b$ decreases thereafter. Hence the upper tail beyond $c'D_1$ costs $\ll\exp(-c''D_1/\log D_1)$ for some $c''>0$ by summing on doubled ranges, slightly decreasing $c'$ to allow rounding.

\smallskip\noindent\emph{Lower bound.}
Since $F\ge\omega$, distinct large primes suffice. Use the full block in Section~\ref{transfer}, so $\mathcal K=[H,2H]\cap\mathbb Z$.

Choose $\lambda<1-a$ sufficiently close to $1-a$ that $cD_{1-a}<D_\lambda$. Fix $c_0$ with $cD_{1-a}/D_\lambda<c_0<1$. Put $D=c_0D_\lambda$, $H=\lceil\e^D\rceil$ and $t=\lfloor A\log(2H)/\log\log(2H)\rfloor+1$. A success gives a violation at a shift with $\log k>cD_{1-a}$. Here $\mu=\lambda L+O(\log L)$ and $\Lambda$ is the model expectation in Lemma~\ref{search}. Since $D$ is a fixed power of $L\ell$ times a constant, $H=X^{o(1)}$ and $t=A D/\log D+O(1)$. Stirling's formula and the one-shift estimate yield
\[
 \log\Lambda\ge
 \frac{AD}{\log D}\left(\log\frac{\e\mu\log D}{A}
 -\frac{\log D}{r}\right)-\mu-O(\log t).
\]
The bracket tends to $-(\log c_0)/r>0$ since $\mu\sim\lambda L$ and $\log D\sim r\ell$. Also $D/\log D\gg L$ with ratio tending to infinity. Thus $\Lambda$ exceeds every fixed power of $B$. The transfer bound proves the claimed exceptional proportion. For any prescribed lower multiplier $c'<1$ sufficiently close to one, choose $a>0$ small and then $c<1$ with $c(1-a)^r>c'$. Together with the upper estimate and a union bound over the signs this proves the first equivalent.

\smallskip\noindent\emph{Localisation.}
The large root $d_*$ exists uniquely on $d>\exp(r)$ for large $L$, since $d^{1/r}/\log d$ increases to infinity there. The preceding bracket calculation shows $d_*\sim D_1$. We prove
\[
 |\log J_\sigma-d_*|\le C_{A,F} d_* E_L .
\]
Indeed put $b(d)=\log(\e L\log d/A)-(\log d)/r$. Its derivative in $\log d$ is $1/\log d-1/r$, between $-1/r$ and $-1/(2r)$ near and above $d_*$. Above $(1+C_{A,F} E_L/2)d_*$ the union estimate therefore sums to $o(1)$, since the $O_F(\log L/L)$ error is absorbed and $E_L d_*/\log d_*\ge L$. For instance on the successive doubled ranges starting at this point the first exponential saving is $\gg C_{A,F} L$ and grows at least geometrically, while the logarithms of their lengths are $O_A(\log L+i)$ at range $i$.

For the lower end take $D=(1-C_{A,F} E_L/2)d_*$, $H=\lceil\exp D\rceil$ and $t$ as in the lower bound above. Replace $y$ by $X^{1/L^{b_0}}$ with a fixed $b_0>4r+12$. Then $\mu=L+O_{A,b_0}(\log L)$. In the preceding lower estimate the bracket is $b(D)+O_{A,b_0}(\log L/L)$, giving $\log\Lambda\ge L$ for $C_{A,F}$ sufficiently large. For a single shift or a pair, the finite estimate in Section~\ref{transfer} with $R=\lceil L^{2r+4}\rceil$ gives error $o(H^{-3})$ since $R\log y=o(\log X)$. Thus $\EE S=\Lambda+o(1)$ and $\EE S(S-1)\le\Lambda^2+o(1)$ by negative association. Chebyshev's inequality completes the proof. Only this lower estimate is asserted uniformly in intervals of power length.

\end{proof}

\section{Exceptional centres and simultaneous bounds}\label{poly}
In Corollary~\ref{optim} a logarithmic penalty has a typical excess of order $L$. We now ask how often that excess stays bounded. The following upper estimate uses only distinct primes. The reverse construction later in this section handles much more than the squarefree part, but gives a larger exponent.
\begin{thm}[Avoiding a logarithmic threshold]\label{endpt}
Let $F\ge\omega$, with no additivity assumption. Fix $C,\gamma>0$, put $u=2^{1/\gamma}$ and $D=(B/L)^{1-1/u}$. For either sign and some $c>0$ depending only on $C,\gamma,\delta$,
\[
 \PP_{\mathcal I}\{2^{F(n+\sigma k)}\le Ck^\gamma\ \text{for all admissible }k\ge1\}
 \le \exp(-cD).
\]
\end{thm}

\begin{proof}
The single-block argument with $H=\lceil B^{\log u}\rceil$, $\lambda=1/u$ and $t=\lfloor\log_2(C(2H)^\gamma)\rfloor+1=L+O(1)$ gives $\log\Lambda\ge(1-1/u+o(1))L$ by Section~\ref{transfer}. Here and below $\log_2$ means base two. This already proves a bound $\exp(-B^a)$ for every fixed $a<1-1/u$. To approach the endpoint we keep the small factors and sum over a band of blocks.

Let $H_0=\lceil B^{\log u}\rceil$, $H_i=2^iH_0$ for $0\le i\le r_0=\lfloor\sqrt L\rfloor$. Use all shifts in the disjoint blocks $[H_i,2H_i)$, and write $N=2H_{r_0}$. Choose $0<\zeta<\min(1,\log u)$ and $Z=B^\zeta$. Condition on any residue of $n$ modulo $Q=\prod_{p\le Z}p$. Each resulting progression has length at least $X^{\delta/2}$ since $\log Q=o(B)$. For each shift the quantity
\[
 b_k=\min\{\lfloor\sqrt L\rfloor,\#\{p\le Z:p\mid n+\sigma k\}\}
\]
is now fixed. Uniformly on the progression and in $i$,
\begin{equation}\label{sm}
 \sum_{H_i\le k<2H_i}u^{b_k}\gg H_i L^{u-1}.
\end{equation}
For this choose also $2\zeta<\log u$. Then $Z^2=o(H_i)$ uniformly and $\log\log Z=O(\log L)$. Lemma~S gives \eqref{sm} for either step $\sigma$.

Use primes $2N<p\le y$, where $\log y=(B/L)^{1/u}$. The mean is
$\mu=\log\log y-\log\log(2N)+O(1)=L/u+O_u(\log L)$.
Take $t_k=\lfloor\log_2(Ck^\gamma)\rfloor+1-b_k=L+O_{C,u}(\sqrt L)$.
At least $t_k$ hits imply a strict violation by $\omega\le F$. The one-shift calculation gives success probability at least
\[
 (1-o(1))\e^{-\mu}\mu^{t_k}/t_k!
 \gg_{C,u} L^{-1/2}\exp((u-1)\mu)u^{-t_k}
 \gg_{C,u} L^{-1/2}\exp((u-1)\mu)u^{b_k}/k.
\]
For the first inequality on the right, a Poisson variable of mean $u\mu=L+O_u(\log L)$ has mass $\gg L^{-1/2}$ at $t_k$ by Stirling. For the last, $\gamma\log_2 u=1$. Summing \eqref{sm} over the blocks gives
$\Lambda\gg\exp((u-1)\mu)L^{u-1}\gg(\log y)^{u-1}=D$.

Here are the constants needed for transfer. Choose an even $m\sim c_0 D$, take $R=\lceil K m L\rceil$ and $z=m/(4\e\Lambda)$. First fix $K$ large in terms of $u$ so the first transfer error in Section~\ref{transfer} is $\le\e^{-2R}$ and $(N+1)^{m+1}\le\e^{R/2}$. Then fix $c_0>0$ small so $z\le1$ and $R\log(10my)\le\delta B/4$, possible because $DL\log y=B$. The second error, even after summation, is $\le \exp(-\delta B/5)$ for large $X$. The progression step is coprime to the tested primes. The proof in Section~\ref{transfer} allows these different thresholds since every success is increasing in its own hit indicators. The model majorant is at most $\e^{-m/(4\e)}+4^{-m}$. Averaging over the progressions proves the result.
\end{proof}
\begin{thm}[Simultaneous polynomial bounds]\label{pol}
Suppose $G=2^F$ with $F$ in the logarithmic class of Section~\ref{setup}. Assume in addition that $G$ is submultiplicative and nondecreasing on powers of each prime. Constants below may depend on $G$.
There are constants $A_\delta,C_\delta>0$ such that at least
$|\mathcal I|\exp(-C_\delta B/L^2)$ integers in $\mathcal I$ satisfy, for both signs and every $k\ge1$ with positive argument,
\[
 G(n+\sigma k)\le C_\delta k^{\e\log 2}(\log(2k))^{A_\delta}.
\]
In particular any fixed exponent above $\e\log 2=1.884169\ldots$ works with a constant multiplier.
\end{thm}
\begin{proof}
For $G$ as here, $G(p)=2$ and $G(p^j)\le (1+j)^{O_F(1)}$. We give the construction behind \cite[Lemma 9]{max} to justify the extension to prime powers after division by a common factor. Put $K=\lfloor B/L^3\rfloor$, $P=10K$, $Q=\prod_{p\le P}p$ and $\rho=\delta/20$. Work on multiples $n=Qb$ in $\mathcal I$. In the band $X^{\kappa2^{-i-1}}<p\le X^{\kappa2^{-i}}$, $p>P$, $i\ge0$, exclude $n\equiv\pm j\pmod p$ for
\[
 1\le j\le J_i=\min(K,\lfloor a_i\rfloor),\qquad a_i=2^i/(i+1)^3 .
\]
Write $V$ for the product of $1-2J_i/p$ over these primes. There are $O(L)$ nonempty bands, each of reciprocal mass at most one for large $X$ by Mertens' theorem. Hence $V\ge\exp(-O(KL))$. For $j\le K$, the least $i_0\ge5$ with $a_{i_0}\ge j$ satisfies $i_0\ll1+\log j$ and $2^{i_0}\ll j(1+\log j)^3$, by minimality and eventual growth faster than $2^{i/2}$. Since $a_i$ is increasing for $i\ge5$, all primes above $P$ dividing $n\pm j$ on the retained set exceed $X^{c_\delta/(j(1+\log j)^3)}$.

For completeness let $\nu_i$ count forbidden hits in band $i$. Put $r_i=2\lceil A(a_i+i+1)\rceil$,
$U_i=\sum_{s=0}^{r_i}(-1)^s\binom{\nu_i}{s}$ and $R_i=\binom{\nu_i}{r_i+1}$.
The product of $U_i$ majorises avoidance. Subtracting $\sum_i R_i\prod_{h\ne i}U_h$ gives a minorant by telescoping, since $0\le U_i-\mathbf1_{\nu_i=0}\le R_i$. In independent residues the band mean is $\mu_i\le2a_i$ and the avoidance probability is at least $\e^{-2\mu_i}$. The ratio of $\EE R_i$ to this probability is at most
$\e^{2\mu_i}(\e\mu_i/(r_i+1))^{r_i+1}$. For a large absolute $A$ the sum of these ratios is below $1/10$, as $r_i\ge2A(i+1)$ and $\mu_i\le r_i/A$. Independence puts both model expectations between $0.8V$ and $2V$, also with any primes omitted and $V$ adjusted accordingly.

Fix $\kappa>0$ so that $\kappa\sum_i(r_i+1)2^{-i}<\rho$, possible since $\sum_i(i+1)^{-3}$ converges. Each squarefree modulus $q$ in either expansion is at most $X^\rho$ and occurs at most once, since a band of size $r_i+1$ identifies the subtraction term. There are at most $q$ classes per modulus. The Chinese remainder theorem therefore incurs total counting error $O(X^{2\rho})$, including on one prescribed class of $b$ modulo $d\le X^\rho$ after omitting the primes of $d$. This is negligible compared with $|\mathcal I|V/(Qd)$ since $\log Q=O(K\log K)=o(B)$ and $3\rho<\delta$. Here the loss from $Q$ and $V$ together is $\exp(O_\delta(KL))=\exp(O_\delta(B/L^2))$. The retained set thus has at least $|\mathcal I|V/(2Q)$ elements. Take uniform probability on this set.

For $g=(k,Q)$ write $m=(n+\sigma k)/g$. We use
\begin{equation}\label{lifts}
 \PP(d\mid m)\le (5/d)\prod_{p\mid d,\,p>P}(1-2K/p)^{-1},\qquad d\le X^\rho .
\end{equation}
Here is the extra justification for small primes. Write $n=Qb$. Then $m=(Q/g)b+\sigma k/g$. A prime dividing both $d$ and $Q/g$ makes the congruence impossible. Otherwise the condition fixes one class of $b$ modulo $d$. In the preceding band sieve omit the sieving primes dividing $d$. The other moduli are coprime to $dQ$, so its upper polynomial has the same model average on this class, with the factor $1/d$ and the same rounding error $O(X^{2\rho})$ in the count. Omission costs at most the displayed product. The denominator lower bound $|\mathcal I| V/(2Q)$ above, with $V\ge\exp(-O_\delta(KL))$, and the upper model bound $2V$ before omission give \eqref{lifts} for large $X$. In particular the only possible primes of $m$ below or equal to $P$ divide $k$.

We give some details of the moment estimates, which are also useful below. For any fixed $s>0$ and $1\le n+\sigma k\le3X$, group the prime factors of $m$ with multiplicity. There are at most $4/\rho$ factors above $X^{\rho/2}$. Group the rest greedily into products at most $X^\rho$. Each closed group except the last exceeds $X^{\rho/2}$, so there are at most $b=\lceil4/\rho\rceil+2$ groups. By submultiplicativity the $s$-th power of $G(m)$ is at most a constant times the sum of $G(d)^{bs}$ over divisors $d\le X^\rho$. Indeed one of the groups has $G$-value at least the geometric mean of their $G$-values. The same argument applies to any part of $m$ supported on a specified set of primes. From \eqref{lifts}, the expected bound is
\begin{equation}\label{coarse}
 \ll_{\rho,s}\exp\left(2^{bs}\sum_{p\ {\rm allowed},\,p\le3X}1/p\right),
\end{equation}
since higher powers cost $O_{\rho,s}(p^{-2})$ and $\sum_{p>P} K/p^2=O(1)$. Thus the full bound is $B^{O_{\rho,s}(1)}$.

Now take $s=1/\log 2$, $t=\log k\le L^2$, and $Y=X^{\rho/(D(1+t))}$ with a large fixed $D$. The possible primes of $m$ have reciprocal mass through $3X$ at most
\[
 t+O_\delta(\log(2+t)).
\]
Indeed primes dividing $k$ contribute $O(\log(2+t))$. For $k\le K$ use the sieve cutoff above and Mertens. For $k>K$ use $L\le t+O(\log(2+t))$. The primes above $Y$ have mass $O_{\rho,D}(\log(2+t))$.

Except on a set of probability $\ll_\delta\exp(-4t)$ the part $m_0$ supported at $p\le Y$ is at most $X^{\rho/2}$. Otherwise it has a divisor between $X^{\rho/4}$ and $X^{\rho/2}$, obtained by multiplying successive prime factors. Sum \eqref{lifts} over those divisors with multiplier $(d/X^{\rho/4})^{1/\log Y}\ge1$. The Euler product costs $\exp(O_\delta(1+t))$, since $p^{1/\log Y}\le\e$ and $1/\log Y\le1/4$ for large $X$. The factor $\exp(-D(1+t)/4)$ proves the assertion with $D$ large.

On the remaining set expand $G(m_0)^s$ by the nonnegative prime-power differences $G(p^j)^s-G(p^{j-1})^s$. Apply the grouping argument with level $X^{\rho/2}$ to $m/m_0$, replacing $\rho$ there by $\rho/2$. Products of the two divisors used are at most $X^\rho$, so \eqref{lifts} and disjoint prime ranges give
\[
 \EE[{\bf1}_{m_0\le X^{\rho/2}}G(m)^s]
 \ll_\delta\exp\big((\e-1)t+O_\delta(\log(2+t))\big).
\]
Here the small-prime Euler factors have linear coefficient $2^s-1=\e-1$ and the large-prime loss is absorbed in the logarithmic error. Since $g\mid k$, monotonicity and submultiplicativity give $G(n+\sigma k)\le G(g)G(m)\le G(k)G(m)$. Markov bounds the probability of failure for large $k$ by
\[
 O_\delta\left(k^{-4}+\frac{G(k)^s}{k}(1+\log k)^{O_\delta(1)-s A_\delta}\right).
\]
Lemma~\ref{mom} gives $\sum_{2^a\le k<2^{a+1}}G(k)^s/k\ll_s (1+a)^{\e-1}$. Thus the series converges for large $A_\delta$. For $\log k>L^2$ and $k\le X$, use \eqref{coarse} with $s$ as above to get a total $\ll B^{O_\delta(1)}\sum_{k>\exp(L^2)}k^{-\e}G(k)^s=o(1)$. Larger $k$ are automatic by the maximal-order bound in the proof of Theorem~\ref{moving}. Choose a fixed starting point making the two tails for both signs cost less than $1/4$ in total. For each of the finitely many smaller shifts \eqref{coarse} is bounded independently of $X$ by the cutoff. Increasing the multiplier controls these shifts at cost below $1/4$, as required.
\end{proof}

\section{The cost of simultaneous small values}\label{profile}
Let $S$ be a nonempty subset of the two signs. At each sign take finitely many tests, at least one, with their own functions $F$ satisfying only $\omega\le F\le\Omega$. Each test has a continuous profile $g:[0,\infty)\to[0,\infty)$ with $g(t)\ge ct$ for some common $c>0$. For fixed integer $J\ge0$ a test has either form
\begin{align}
 F(n+\sigma j)&\le Lg(j/L)\quad(j>J),\label{testa}\\
 \sum_{j>J}2^{F(n+\sigma j)-Lg(j/L)}&\le b,\qquad b>0\ \text{fixed}.\label{testb}
\end{align}
Let $g_\sigma$ be the pointwise minimum of the profiles at sign $\sigma$, and put
\[
 \mathcal C=\sum_{\sigma\in S}\int_0^\infty h(\min(1,g_\sigma(t)))\,dt .
\]
Only $t\le1/c$ contributes. Write $\mathcal E$ for the event that all tests pass.
\begin{thm}[Profile law]\label{joint}
Uniformly on $\mathcal I$,
\[
 \PP_{\mathcal I}(\mathcal E)\le\exp(-\mathcal C L^2+o(L^2)).
\]
For every sufficiently large fixed $J$ there is equality on this logarithmic scale, even if divisibility of $n$ by any fixed positive integer is also required. If every $g_\sigma(0)>0$, equality holds already for $J=0$.
\end{thm}
\begin{proof}
\emph{Upper estimate.} At each tested shift $\omega(n+\sigma j)\le Lg_\sigma(j/L)+C$ with $C\ge0$ fixed, since a single summand cannot exceed the budget. Take $J<j\le C_0L$ with $C_0>1/c$, using primes $L^3<p\le X^{1/L^{10}}$. The finite transfer estimate in Section~\ref{transfer} with degree $\lceil L^4\rceil$ has error at most $\exp(-L^3)$, since the total model mean is $O(L^2)$. For each signed shift write $a_i$ for the cap, $v_i=\min(1,a_i/L)$ and $N_i$ for the number of hits. Multiplying the one-prime factors gives
\[
 \PP_{\rm model}(N_i\le a_i\ \forall i)
 \le\EE_{\rm model}\prod_i v_i^{N_i-a_i}
 \le\exp\left(-L\sum_i h(v_i)+O(L\log L)\right).
\]
Indeed, the factor at $p$ is $1-\sum_i(1-v_i)/p$ before multiplication by the deterministic powers, and the reciprocal mass is $L+O(\log L)$. Riemann sums give the asserted integral.

\smallskip\noindent\emph{Construction for the lower estimate.}
It suffices to meet \eqref{testb} for $\Omega$ and the minimum profile at each sign with a common budget strictly below $1$ and all individual budgets. This stronger event implies even the pointwise tests. When $J>0$ we still impose the sieve conditions below at the first $J$ shifts, but we do not test their final values.

We give details of the modification of \cite[Sections 7--8]{max} for the lower bound. Use $M=\lceil C_0 L\rceil$, $P=10M$, $z=X^{1/L^{10}}$, $\rho=\delta/200$ and $J_1=\lceil(\log L)^2\rceil$. Choose $C_0$ large depending on $\delta$ and the common lower slope $c$. For both signs and $1\le j\le M$, impose the following conditions.
\begin{itemize}
\item Require $q_0\mid n$, where $q_0$ is the product over $p\le P$ of the least power of $p$ exceeding $L^{10}$. For $j\le L^4$ the small-prime part of $n+\sigma j$ therefore divides $j$. This congruence includes any desired fixed modulus for large $X$.
\item Forbid squares at $P<p\le z$ and allow at most $k_{\sigma,j}$ distinct primes there. Set $k_{\sigma,j}=\lfloor L\rfloor$ for unused signs. For used signs set it to zero for $j\le J_1$ and otherwise to
\[
 \max(0,\lfloor\min(L,L g_\sigma(j/L))-L^{4/5}\rfloor).
\]
\item At each used sign and $j\le J_1$, in prime band $X^{\kappa 2^{-i-1}}<p\le X^{\kappa 2^{-i}}$ above $z$ forbid a hit whenever $j\le 2^{i/4}$, for $i\ge0$. Here $\kappa$ is small depending only on $\rho$.
\end{itemize}

We adapt the argument of \cite[Lemmas 18--20]{max} to the new caps and give the estimates explicitly. The set $\mathcal A$ so obtained satisfies
\begin{align}
 \log(|\mathcal A|/|\mathcal I|)
 &\ge -L\sum_{\sigma=\pm,\,j\le M}h(k_{\sigma,j}/L)-O(M\log L),\label{cost}\\
 \PP_{\mathcal A}(d\mid n+h')&\le(5/d)\prod_{p\mid d}(1-2M/p)^{-1}
 \quad(d\le X^\rho,\ p\mid d\Rightarrow p>P).\label{cond}
\end{align}
We record why the changed caps preserve both estimates. In the independent model at primes in $(P,z]$ force exactly the indicated numbers of single hits above $L^6$ and no other hits. Empty states cost at most $2ML+O(M\log L)$ in the negative logarithm. A single hit at a specified shift has weight $(1/p-1/p^2)/(1-2M/p)\ge1/p$ relative to the empty state. At each of $O(ML)$ labelled places the unused reciprocal mass is at least $L-O(\log L)$, since primes used are above $L^6$. Divide by $\prod k_{\sigma,j}!$ and apply Stirling. This yields the main cost in \eqref{cost}. Also $\log q_0=O(M\log L)$.

For the bands the mean number of exclusions is $\mu_i\le 2\min(J_1,2^{i/4})$ per band and their total is $O(J_1\log L)$. Truncate inclusion--exclusion at even degrees $r_i=2\lceil D2^{i/2}\rceil$. The next binomial moment divided by the avoidance probability is at most
$\exp(2\mu_i)(\e\mu_i/(r_i+1))^{r_i+1}$.
For large fixed $D$ the sum of these bounds is below $1/10$. The product of the upper polynomials majorises joint avoidance. Subtracting for each band its next binomial term times all the other upper polynomials gives a minorant by telescoping. Independence puts the two expectations between $0.8$ and $2$ times the band avoidance probability. This holds also on omitting primes.

Choose $\kappa$ with $\kappa\sum_i(r_i+1)2^{-i}<\rho$. All products of band primes used are $\le X^\rho$, giving a total rounding error $O(X^{2\rho})$ since a modulus $q$ has at most $q$ classes and its band sizes identify its term. On each class with $q_0\mid n$, and optionally a divisor condition modulo $d$ as in \eqref{cond} with its primes omitted, there are at least $X^{\delta/2}$ terms. The transfer of Section~\ref{transfer} at degree $\lceil L^4\rceil$ for primes in $(P,z]$ costs $\le\exp(-L^3)$ there. To include square flags, each hit specifies a state modulo $p^2$ (single or multiple), with at most $p^2$ classes, so the rounding bound can be taken as $(100Mz^3)^{\lceil L^4\rceil} X^{-\delta/2}$. The number of occupied primes has model mean $O(ML)$.

To see that the error may be summed, apply the state comparison on each band class separately, keeping its actual relative size as a multiplier. Replace these sizes by model sizes only after conditioning on the fixed congruences. The total rounding cost in the counts is then $O(X^{2\rho})$ even with the absolute coefficients, since each band modulus occurs at most once in each bounding polynomial. The sum of absolute model weights in the band expansions is $\le (1+O(\log L))\exp(O(J_1\log L))$ by multiplying the unsigned factors. These errors are negligible relative to the probabilities in \eqref{cost}, with the extra $1/d$ when a divisor is tested.

For the upper bound on the joint event with $d\mid n+h'$, erase all tests at primes dividing $d$. This enlarges the admissible set. The remaining tests have the same model law on the progression. In the unrestricted model the event with erased tests together with empty states at the erased primes implies the full event. Each empty state has probability at least $1-2M/p$. Restoring these states therefore costs at most the product in \eqref{cond}, proving both claims.

Dividing the sum of $h$ in \eqref{cost} by $L$ gives $\mathcal C+o(1)$ by uniform continuity on compact intervals, since $J_1=o(L)$ and $C_0>1/c$. We now verify that at least half of $\mathcal A$ satisfies the required stronger tests.

\smallskip\noindent\emph{Shifts through $M$.}
For the divisor count restricted to primes above $Z$, the grouping proof of \eqref{coarse} with $G=\tau$ and \eqref{cond} give
\[
 \EE_{\mathcal A}\tau_{>Z}(n+\sigma j)\ll_\rho(1+B/\log Z)^{D_\rho}
 \quad(P\le Z\le X,\ 1\le j\le X/2).
\]
There are no repeated primes in $(P,z]$ for $j\le M$. By \eqref{cond} the probability of any repeated prime in $(z,X^{\rho/2}]$ at these shifts is $O(M/z)$. Larger primes contribute at most $4/\rho$ factors. Outside this exceptional set,
\[
 2^{\Omega(n+\sigma j)}\le 2^{4/\rho}j\,\tau_{>P}(n+\sigma j)
 \quad(j\le M)
\]
because the part up to $P$ divides $j$. For $\sigma\in S$ and $j\le J_1$, all allowed primes above $P$ exceed $X^{\kappa 2^{-\lceil4\log_2(1+j)\rceil}}$ by the cap zero and the bands. Thus the right hand side has mean bounded by a fixed polynomial in $1+j$. Its weighted sum over $J<j\le J_1$ can be made arbitrarily small by fixing $J$ large because the weights are at most $2^{-cj}$. If $g_\sigma(0)>0$, continuity gives exponential decay in $L$ throughout this range even with $J=0$.

For $\sigma\in S$ and $J_1<j\le M$, the cap and the moment at $Z=z$ bound the expected contribution per shift outside the exceptional set by
\[
 \ll_\rho M L^{O_\rho(1)}\max(2^{-cJ_1},2^{-L^{4/5}}).
\]
Here a cap rounded down to zero saves the full weight, and otherwise subtracting $L^{4/5}$ gives the second saving.

\smallskip\noindent\emph{Shifts beyond $M$.}
For $M<j\le L^4$ consider the part supported above $P$ and work on $\mathcal A$. For $L^4<j\le 4B/(c\log 2)$ consider the whole integer and work on $\mathcal I$ before conditioning. In either range the divisor moment bound for the indicated part is $\exp(O_\rho(L))$. In the second range use the same grouping argument with $\PP_{\mathcal I}(d\mid n+\sigma j)\le2/d$ for $d\le X^\rho$. Hence $\omega>cj/6$ on this part has probability at most $\exp(O_\rho(L))2^{-cj/6}$.

The event $\Omega-\omega>cj/6$ on the indicated part has probability $O(\exp(-c'j))$ for some $c'>0$. Indeed primes above $X^{\rho/4}$ contribute $O_\rho(1)$ factors. For remaining exponents $a_p$ the product of $p^{\lfloor a_p/2\rfloor}$ therefore has logarithm at least $(cj/14)\log 2$ for large $X$. Multiply its prime factors one at a time to obtain $q'$ with $\exp(c''j)\le q'\le X^{\rho/2}$ by taking $0<c''<\min(c\log 2/14,\rho c\log 2/16)$. Indeed $c''j\le\rho B/4$ and the last factor is at most $X^{\rho/4}$. Then $(q')^2\mid n+\sigma j$. Sum \eqref{cond}, or $2/(q')^2$ in the second range, using convergence of $\sum_{m\ge1}(5/4)^{\omega(m)}m^{-3/2}$.

The omitted part at $j\le L^4$ has $\Omega\le\log_2 j<cj/6$ in this range. Take $C_0$ sufficiently large. Summing the failure probabilities gives $o(1)$ even with the conditioning cost $\exp(O(L^2))$ in the second range. Thus these shifts have $\Omega\le cj/2$ and their total weighted contribution is $o(1)$. Beyond $4B/(c\log 2)$ sum the deterministic bound $(2X+j)2^{-cj}$. Markov's inequality on the earlier ranges now leaves at least half of $\mathcal A$, as claimed.
\end{proof}

\begin{cor}[Shape of an active constraint]\label{shape}
Assume the matching case of Theorem~\ref{joint} and condition on $\mathcal E$. For a fixed sign $\sigma\in S$, compact interval $K\subset(0,\infty)$ and $\varepsilon,\eta>0$, the probability that at least $\eta L$ indices $j/L\in K$ have
\[
 \frac{\omega(n+\sigma j)}L<\min(1,g_\sigma(j/L))-\varepsilon
\]
is $\le\exp(-c_{\varepsilon,\eta}L^2)$ for large $X$. Where $g_\sigma\le1$ on $K$, the normalised count therefore follows the profile apart from a vanishing proportion of shifts, in conditional probability.
\end{cor}
\begin{proof}
Choose $\lceil\eta L\rceil$ such indices in at most $\exp(O_K(L))$ ways. In the upper estimate increase $C_0$ to cover $K$ and lower the selected normalised caps from $v_i$ to $v_i-\varepsilon/2$. Only $v_i\ge\varepsilon$ matters. The continuous difference $h(v-\varepsilon/2)-h(v)$ has a strictly positive minimum on $[\varepsilon,1]$ when $0<\varepsilon<1$. Larger $\varepsilon$ gives an empty event. The upper estimate gains a fixed multiple of $L^2$ in the negative logarithm. Divide by the matching lower bound. On an active interval the original tests supply the complementary bound $\omega/L\le g_\sigma+O(1/L)$.
\end{proof}

\paragraph{A nonlinear example.}
At one sign impose both a cap with $g_1(t)=2t$ and a weighted test with $g_2(t)=t+1/4$. Their minimum changes at $t=1/4$. The joint cost is
$\tfrac12\int_0^{1/2}h(v)\,dv+\int_{1/2}^1h(v)\,dv$.
It strictly exceeds each separate cost because each constraint is stricter on an interval of positive length below level one. More generally $g(t)=t+t^2$ gives $\int_0^1 h(v)/\sqrt{1+4v}\,dv$ by substitution. These examples require no monotonicity assumption in the theorem.

\section{Last violations, barriers and divisor sums}\label{applications}
\subsection{Problem 679. Two scales for the last violation}
For each $A>1$ the question is whether infinitely many $n$ satisfy both backward inequalities of \cite[Conjecture 4]{lau} for all $k$ from some fixed $k_0$ through $n-1$. For either sign let $J_\sigma$ refer to $\omega$ in Theorem~\ref{moving}, and let $U_\sigma$ be the last shift with $\Omega(n+\sigma k)\ge A\log_2 k$, with the usual fallback $1$.
\begin{cor}\label{app679}
For both signs simultaneously, in probability,
\[
 \log J_\sigma\sim \left(\frac{\e L\ell}{A-1}\right)^{A/(A-1)},\qquad
 \frac{\log U_\sigma}{L}\longrightarrow
 \begin{cases}
  1/(A-1),&A\le 2\log 2/(2\log 2-1),\\
  v\log 2/A,&A>2\log 2/(2\log 2-1),
 \end{cases}
\]
where $h(v)/v=\log 2/A$ and $1<v<2$ in the second case. The last violation of either inequality obeys the narrower window of Theorem~\ref{moving}.
\end{cor}
\begin{proof}
Use Theorem~\ref{moving} for $\omega$ and Corollary~\ref{linear} for $\Omega$ with $q=2$, $a=A/\log 2$, $b=0$. Since $L=o(D_1)$, the last distinct-factor violation comes later with probability tending to one.
\end{proof}
For the multiplicity test there is a stronger conclusion. Let $D$ denote the limit in the second formula and let $A_c=2\log 2/(2\log 2-1)$. On every $\mathcal I$ with $\delta>1/A$, Theorem~\ref{sharpB} gives
\[
 \log U_\sigma=DL-
 \begin{cases}
  0,&1<A\le A_c,\\
  \ell/(2(A\log_2 v-1)),& A>A_c
 \end{cases}
 +O_{\PP}(1).
\]
The non-strict comparison is sandwiched by strict tests with fixed offsets $0$ and $-1$. The threshold $1/A$ is sharp by the same power-of-two example. The result concerns the multiplicity test alone. The distinct-prime violation typically occurs much later.

The transition occurs at $A=3.58869945\ldots$. A fixed block size cannot expose both scales. The equivalent is for the logarithm of the shift, which does not give a relative equivalent for the shift itself.

\subsection{Problem 826. Linear and polynomial bounds}
The question asks for infinitely many $n$ with $\tau(n+k)\le Ck$ for every $k\ge1$ and a common constant $C$. For either sign let $M_\sigma=\max_k\tau(n+\sigma k)/k$ and let $T_{\sigma,C}$ be the last strict violation of $\tau(n+\sigma k)\le Ck$, taking $1$ for an empty set.
\begin{cor}\label{typ}
For fixed $C>0$ the proportion on $\mathcal I$ passing the linear test is $\le\exp(-c_{C,\delta}\sqrt{B/L})$ for some $c_{C,\delta}>0$. On every $\mathcal I$ define $v_*>1$ by $h(v_*)=v_*\log 2$, and put $d_*=v_*\log 2=2.98820629\ldots$, $w_*=\log_2 v_*$. Then
\[
 \log M_\sigma=L+O_{\PP}(1),\qquad
 \log T_{\sigma,C}=d_*L-\frac{\ell}{2(w_*-1)}+O_{\PP}(1).
\]
For $1\le t\le B^{h(2)}$ one has
$\PP_{\mathcal I}(M_\sigma>tB)\asymp 1/t$, with the upper bound for all $t\ge1$. In particular $\EE_{\mathcal I}M_\sigma\asymp BL$.
For both signs together at least $|\mathcal I|\exp(-O_\delta(B/L^2))$ centres satisfy
\[
 \tau(n+\sigma k)\ll_\delta k^{\e\log 2}(\log(2k))^{A_\delta}\qquad(k\ge1).
\]
\end{cor}
\begin{proof}
Use Theorems~\ref{endpt} and \ref{pol} with $F=\log_2\tau$, $G=\tau$. Apply Theorem~\ref{sharpB} with $a=1/\log 2$ and $c=\log_2 C$, and Theorem~\ref{sharpC} with $r=2$.
\end{proof}
The exponent $\e\log 2=1.88416938\ldots$ is explicit, while \cite[Corollary 1.2]{lau} gives an unspecified polynomial exponent. The logarithmic factor can be absorbed into any fixed increase of the exponent. The gap to one persists.

\paragraph{Beyond the ordinary divisor function.}
For $r\ge2$ use $F=\log_r\tau_r$ and $G=2^F$. Submultiplicativity follows since an ordered factorization of $ab$ can be obtained by coordinatewise multiplication of factorizations of $a$ and $b$, by splitting the exponents at each prime. Thus Theorem~\ref{pol} gives a simultaneous bound for $\tau_r$ with exponent $\e\log r$ and a logarithmic factor. In the other direction, Theorem~\ref{endpt} with $\gamma=1/\log_2 r$ bounds the fraction passing $\tau_r(n+k)\le Ck$ by $\exp(-c(B/L)^{1-1/r})$. Theorem~\ref{sharpC} gives the tight logarithmic error and the reciprocal tail for these higher divisor functions.

\subsection{Problem 413. Counting barriers}
With $m=n-j$, the condition $m+\omega(m)\le n$ for every $1\le m<n$ becomes a backward barrier of slope one. For the linear profiles $g(t)=\alpha+Ct$, $0\le\alpha\le1$, the cost per sign is $R(\alpha)/C$, where
\[
 R(\alpha)=\int_\alpha^1h(v)\,dv
 =\tfrac14-\alpha+\tfrac34\alpha^2-\tfrac12\alpha^2\log\alpha,\qquad R(0)=\tfrac14 .
\]
\begin{cor}\label{rel}
For $F=\omega$ or $\Omega$ and fixed $C>0$,
\[
 \PP_{\mathcal I}\{F(n-j)\le Cj\ (1\le j<n)\}
 \le\exp(-L^2/(4C)+O_C(L\log L)).
\]
If the first $J$ shifts are omitted for any sufficiently large fixed $J$, the logarithm of the probability is $-(1/(4C)+o(1))L^2$. For sufficiently large fixed $C$ this equality holds with $J=0$. It also holds at slope one with a sufficiently large additive allowance in the bound, with leading cost $1/4$.
\end{cor}
\begin{proof}

Take $m=\lfloor L/C\rfloor$, primes $L^3<p\le X^{1/L^{10}}$ and the first $m$ backward shifts. The transfer estimate of Section~\ref{transfer} with the indicated new prime range, $\mu=L+O(\log L)$ and $R=\lceil L^4\rceil$ has error at most $\e^{-L^3}$. In the model write $N_k$ for the hits and $v_k=Ck/L$. The required probability in the model is bounded above by
\[
 \EE_{\rm model}\prod_{k\le m}v_k^{N_k-Ck}
 \le\exp\left(-L\sum_{k\le m}(1-v_k+v_k\log v_k)+O_C(L\log L)\right),
\]
by multiplying the one-prime factors $1-\sum_{k\le m}(1-v_k)/p$. The integral of $1-v+v\log v$ over $[0,1]$ is $1/4$. The monotone Riemann sum has bounded unscaled error. This gives the stated bound.

Apply Theorem~\ref{joint} with $g(t)=Ct$ for the matching bounds. In its proof the constants for the early shifts can be taken uniformly for $C\ge1$, using the common lower slope one. The sum of a fixed polynomial in $1+j$ times $2^{-Cj}$ tends to zero with $C$, permitting $J=0$. For a large additive allowance at slope one, keep all early shifts and choose a fixed large budget in the weighted test for $\Omega$. Its early expectation outside the square exceptions is bounded, and later contributions tend to zero in probability. Taking base-two logarithms term by term proves the relaxed bound. The corresponding upper bound follows by adding the allowance to the tilt caps, which leaves the leading cost unchanged.
\end{proof}
Lau \cite[Corollary 1.5]{lau} gives existence with an initial segment omitted. For the exact condition, $n-1$ must be a prime power for $n>2$. If $n-1$ is an odd prime, then $n-2$ is even and has at most one distinct odd prime factor. This illustrates the additional restrictions at the head.

\subsection{Problem 257. The arithmetic of the first shifts}\label{mapp}
Problem 257 asks whether every infinite subsum of $\sum_{d\ge1}(2^d-1)^{-1}$ is irrational. For the certificate used in \cite{uhl}, write
\[
 C_4(n)=\sum_{j\ge1}2^{-j}\#\{d\mid n+j:4<d<n+j\}.\]
We shall use the constants
\[
 a_d=1+{\bf1}_{d>4},\quad
 c_*=\sum_{d\ge2}\frac{a_d}{2^d-1}=0.67053316197\ldots .
\]
Here the term $d=n+j$ is excluded. The threshold $3/4$ enters the window argument of \cite{uhl}. A single successful position does not certify an infinite subsum. The selected-divisor test in \cite{selected} depends on the representation. Here we count every eligible divisor.

\paragraph{Earlier results and the present refinement.}
Hong \cite[\S7.2]{uhl} proved that for $n\ge36$ with $12\mid n$, the inequality $C_4(n)<3/4$ forces $n+1$ and $(n+2)/2$ to be prime. Theorem~\ref{four} starts at $37$, removes the divisibility assumption, forces $120\mid n$ and adds the primes $1+n/3$ and $1+n/4$. For general $H$, the observation following \cite[Corollary 23]{max} gives the initial prime conditions at $C_4(n)\le c_*+2^{-H-2}$ for $n>(H+8)^3$. Below we permit twice that excess, with a strict inequality, from $n\ge(H+4)^3$.

\begin{thm}[A lower envelope and four forced primes]\label{four}
For integers $D\ge5$ and $n\ge D^2$,
\begin{equation}\label{env}
 C_4(n)\ge \sum_{2\le d\le D}a_d\,\frac{2^{n\bmod d}}{2^d-1}.
\end{equation}
Consequently $\liminf C_4(n)\ge c_*$. If $n\ge 37$ and $C_4(n)<3/4$, then
\[
 120\mid n,\qquad n+1,\quad n/2+1,\quad n/3+1,\quad n/4+1
 \quad\text{are all prime}.
\]
Such an $n$ satisfies $\omega(n+j)\le j$ for every $j\ge1$.
More generally, for integers $H\ge 2$, $n\ge(H+4)^3$ and $C_4(n)<c_*+2^{-H-1}$, every $j\le H$ divides $n$ and every $n/j+1$ is prime.
\end{thm}
\begin{proof}
When $d\mid n+j$ and $2\le d\le D$, the proper divisor $(n+j)/d$ is above $D$. Include it once, and include $d$ itself if $d>4$. All these divisors are distinct at the fixed shift. Sum over $j=d-(n\bmod d),2d-(n\bmod d),\ldots$ to prove \eqref{env}. Any divisor strictly between $D$ and $(n+j)/D$ can still be added at cost $2^{-j}$.

For the fixed $3/4$ test, the first 24 terms already suffice for $37\le n<400$. Their minimum there is $15191159/2^{24}$ at $n=72$, by the following integer calculation, reproduced in the supplement.
\begin{verbatim}
def terms(n):
    return sum(2**(24-j)*sum((n+j)%d == 0 for d in range(5,n+j))
               for j in range(1,25))
assert min((terms(n), n) for n in range(37,400)) == (15191159,72)
\end{verbatim}
The starting point is sharp, since $C_4(36)<0.704$ by summing 24 terms and bounding the rest by $(36+26)2^{-24}$.

Assume now $n\ge400$. Take $D=10$. At zero the bound is $\tfrac{11318618629}{16929355905}>0.6685$. A nonzero residue at $2$ or $3$ costs at least $1/7$ above this baseline. Hence $6\mid n$. A nonzero residue at $4$ now costs $3/15$, and once $4\mid n$, a nonzero residue at $8$ costs $30/255$. Thus $24\mid n$. At $5$ a residue of at least two costs at least $6/31$. Residue one would give residue six at $10$ since $n$ is even, costing $126/1023$ there. This proves $120\mid n$.

Suppose $m=1+n/j$ is composite for $j\le4$. Let $p$ be its least prime factor. Then $m/p\ge\sqrt m>10$. For $j\le3$, if $jp>10$ the extra divisor $jp$ costs at least $1/8$. If $jp\le10$, the residue at $d=jp$ is $jp-j$, so the surplus is
$a_d(2^{d-j}-1)/(2^d-1)$. For $d>4$ this is at least $2^{-j}$ since $d\ge2j$. For $d\le4$ the only possibilities are $(j,d)=(1,2),(1,3),(2,4)$, all excluded by $120\mid n$. For $j=4$ the integer $m$ is coprime to $30$, so $p\ge7$. Both $2p$ and $4p$ are extra, costing $1/8$ together. Every case contradicts the budget. The primality of $n+1$ and $1+n/2$ gives the barrier for $j=1,2$. For $j\ge3$, $\tau(n+j)<5+(3/4)2^j<2^{j+1}$, which proves it for the remaining shifts.

Finally take $D=H+4$. The omitted baseline is at most $2^{1-D}/(1-2^{-D-1})<2^{-H-2}$. A nonzero residue for $2\le d\le H$ costs more than $2^{-H}$. Thus $j\mid n$ for $j\le H$. If $1+n/j$ is composite, choose its least prime factor $p$ as above, with $m/p>D$. When $jp>D$ the extra divisor costs at least $2^{-H}$. When $jp\le D$ it must exceed $H$ since it cannot divide both $n$ and $j$. Its surplus is at least $2^{-j}$ if $jp>4$. For $jp\le4$ the possibilities listed above have surplus at least $1/5$ (in the case $(2,4)$) or $1/3$. These exceed $2^{-H-1}+2^{-H-2}$ for $H\ge2$. This finishes the proof.
\end{proof}

\paragraph{An explicit example.}
Take $n=18{,}164{,}160=120\cdot151{,}368$. The four primes in Theorem~\ref{four} are
\[
 18{,}164{,}161,\quad 9{,}082{,}081,\quad 6{,}054{,}721,\quad 4{,}541{,}041.
\]
The first $60$ terms give $856127536130666955/2^{60}$. Bounding the count at offset $j$ by $n+j$ bounds the omitted tail by $(n+62)2^{-60}$. Consequently
\[
 0.742572267678<C_4(n)<0.742572267694<3/4.
\]
An exhaustive integer calculation in the supplement finds this as the unique such $n$ in $[37,20{,}000{,}000]$. It also finds precisely $5{,}516{,}280$, $16{,}831{,}080$ and $18{,}164{,}160$ in $[216,20{,}000{,}000]$ below $c_*+1/8$. For reproducibility, put $f(m)=\#\{d\mid m:4<d<m\}$ and $V_n=\sum_{j=1}^{80}2^{80-j}f(n+j)$. The backward update is
\[
 V_n=2^{79}f(n+1)+(V_{n+1}-f(n+81))/2 .
\]
The error in $2^{80}C_4(n)$ is at most $n+82$. Expanding $c_*$ in the same weights gives coefficients $\sum_{2\le d\mid j}a_d\le2j$, so its scaled tail is at most $164$. These bounds decide every comparison in the scan. The scan is independent of the proof above.

\paragraph{Fixed budgets.}
Theorem 12 of \cite{uhl} gave the coefficient $0.1$ in an exponential upper bound for small certificates in arithmetic progressions. Corollary 23 of \cite{max} improves it to $1/4+o(1)$ in the same range of moduli. In its notation $A_4=c_*$. In particular $C_4(n)>c_*$ eventually, and under \cite[Hypothesis 22]{max} for every fixed $b>c_*$,
\[
 \PP\{12\mid n,\ C_4(n)<b\}=\exp(-(1/4+o(1))L^2).
\]
This fixed-budget statement and the conditional equality $\liminf C_4(n)=c_*$ are results of \cite{max}. We now allow the budget to vary.

\begin{thm}[Growing budgets and truncated tails]\label{floor}
For every fixed $0<\alpha<1$,
\[
 \PP_{\mathcal I}\{C_4(n)\le2^{\alpha L}\}
 =\exp(-(R(\alpha)+o(1))L^2).
\]
For every fixed $b>0$ the probability of $C_4(n)\le b$ is at most $\exp(-L^2/4+O_{b,\delta}(L\log L))$. For the tail alone at any fixed positive budget the logarithmic rate $1/4$ holds unconditionally once a sufficiently long fixed initial segment is omitted.
\end{thm}
\begin{proof}
The weighted sum $\sum_{j\ge1}2^{-j}\tau(n+j)$ lies between $C_4(n)$ and $C_4(n)+5$. On omitting the first $J$ terms the difference is at most $5\cdot2^{-J}$. Apply Theorem~\ref{joint} with $F=\log_2\tau$ and $g(t)=\alpha+t$, using budget one for the lower bound and two for the upper bound after scaling by $2^{-\alpha L}$. At fixed budget use the tilt in Corollary~\ref{rel} with additive allowance $\max(0,\log_2(b+5))$ to obtain the stated error. For the truncated test use Theorem~\ref{joint} with $g(t)=t$ and fixed budgets $b$ and $b+5\cdot2^{-J}$.
\end{proof}

\begin{cor}[Approaching the certificate floor]\label{near}
For every fixed $a_0\ge1$, uniformly for integers $2\le H\le L^{a_0}$,
\[
 \PP_{\mathcal I}\{C_4(n)<c_*+2^{-H-1}\}
 \le\exp\big(-HL-L^2R(\min(H/L,1))+O_{a_0,\delta}((H+L)\log L)\big),
\]
where $R(1)=0$. For example, $H=\lfloor L\rfloor$ replaces the fixed-budget coefficient $1/4$ in the upper bound by $1$.
\end{cor}
\begin{proof}
Test shifts up to $m=\max(H,\lfloor L\rfloor)$ with primes
$(H+L)^3<p\le y=X^{1/L^{a_0+8}}$. At $j\le H$ there can be no hit, since $n+j=j(1+n/j)$ by Theorem~\ref{four} with the second factor prime and larger than $y$. At $H<j\le L$ the budget is below one, so $\tau(n+j)\le 2^j+5$, giving $\omega(n+j)\le j+2$. In the product of the one-prime factors in the proof of Corollary~\ref{rel} use tilt zero at the first $H$ shifts (with $0^0=1$) and $v_j=\min(1,(j+2)/L)$ at the others. The reciprocal mass is $L+O_{a_0}(\log L)$, so the logarithm of the model upper bound is
\[
 -HL-L\sum_{H<j\le L}h(v_j)+O_{a_0}((H+L)\log L).
\]
For $H<L$, shifting the decreasing summand by two places costs at most two terms of size one. Integral comparison then costs at most one more term. This gives error $O(L)$ after multiplication. For $H\ge L$ both the sum and integral vanish. The transfer bound of Section~\ref{transfer} with degree $\lceil L^{a_0+4}\rceil$ has error at most $\exp(-L^{a_0+3})$. This proves the claim without using a prime-tuples hypothesis.
\end{proof}

\medskip\noindent\textbf{A conditional comparison for problem 413.}
Take the negative-shift analogue of \cite[Hypothesis 22]{max}. More precisely, for every fixed $J_0\ge4$ and integer $P_0>\max(10(J_0+1),J_0^2)$ put $m_1=\operatorname{lcm}(1,\dots,P_0)$. Suppose that $\gg T/(\log T)^{J_0}$ integers $t\in[T,2T]$ make all the forms $(m_1/j)t-1$, $1\le j\le J_0$, prime. Suppose also that for some fixed $\vartheta>0$ independent of the tuple, and every $d\le T^\vartheta$, these integers are uniform among classes where the product of the forms is coprime to $d$, with relative error $O(T^{-\eta})$ for some $\eta>0$ depending on the tuple.

Then the exact backward barriers, for either $\omega$ or $\Omega$, have proportion $\exp(-(\tfrac14+o(1))L^2)$ on $[X,2X)$. Indeed, for $j\le J_0$ one has $\Omega(n-j)=\Omega(j)+1\le j$. Choose $0<\rho<\min(1,\vartheta)/100$ and use the construction in the proof of \cite[Corollary 23]{max} with $n=m_1t$, $T=X/m_1$, omitting the first $J_0$ negative shifts from the sieve. For $p\le P_0$ one has $p\mid m_1/j$, since $p^{v_p(j)+1}\le j^2$ when $p\mid j$ and $p\le P_0$ otherwise. Thus these forms avoid zero modulo $p$. The condition $q_0\mid n$ fixes the allowed zero class modulo $q_0/(q_0,m_1)$, at model cost at most $\log q_0$ in the negative logarithm. The excluded roots are now $j/m_1$ instead of $-j/m_1$ modulo primes above $P_0$, so their number is unchanged. At $p>P$ a permitted class modulo $p^a$ has mass $p^{-a}(1-J_0/p)^{-1}$ in the model. Deleting the tests there and restoring an empty state costs at most $(p-J_0)/(p-2M)$, giving exactly the majorant $p^{-a}(1-2M/p)^{-1}$ in \eqref{cond}. For clarity, the transfer in \cite[\S10]{max} uses only moduli at most
$q_0dX^\rho z^{2\lceil L^4\rceil}\le X^{2\rho+o(1)}<T^\vartheta$.
One may decrease $\vartheta$ below one, so each prime value exceeds the moduli. For the band polynomials $B^-\le{\bf1}_{\rm bands}\le B^+$ and the truncated state indicator $G$ with pointwise error at most $E\ge0$, a lower polynomial for the joint indicator is $B^-G-(2B^+-B^-)E$, since $|B^-|\le 2B^+-B^-$. The upper polynomial is $B^+(G+E)$. After extracting the mass of the zero class and any prescribed divisor class, the unsigned model sums are $\exp(O(ML+J_1\log L))$ by the product bounds in \cite[\S10]{max}. The relative error $O(T^{-\eta})$ therefore remains negligible against the model cost $\exp(-O(L^2))$. The omitted $J_0$ shifts change the cost by $O(J_0L)$, and changing the single-hit denominators from $p$ to $p-J_0$ costs $O(\sum_{p>P}MJ_0/p^2)=O(J_0)$ in the logarithm of the empty probabilities. The estimates in the proof of Theorem~\ref{joint} apply with slope one, omitting $j\le J_0$. The constants in the early polynomial bound depend only on the fixed level, so one can choose $J_0$ to make the early failure probability less than $1/4$. For $j>L^4$ the cost of conditioning on the tuple and sieve together is still $\exp(O(L^2))$. This gives the lower bound, and Corollary~\ref{rel} supplies the upper bound. This is a separate assumption on a different system of forms.

\section{Runs in a moving window. Problem 452}\label{runs}
Problem 452 asks for the longest interval in $[X,2X]$ on which $\omega(m)>\log\log m$ throughout. Yu \cite[Theorem 1 and Corollary 2]{yu452} gives a global upper bound $X^{(1+o(1))/\log\log X}$ by finding interruptions in every sufficiently long interval. We ask how long a run a typical observer sees in a much smaller window. Even at this scale, the individual central limit theorem does not control a run of growing length.

For fixed real $z$ let $R_z(n,H)$ be the longest string of consecutive $j$ in $1\le j\le H$ for which
\[
 \omega(n+j)>\log\log(n+j)+z\sqrt{\log\log(n+j)}.
\]
An empty string has length zero. Write $p_z=1-\Phi(z)$ for the standard Gaussian upper tail.
\begin{thm}[Longest runs in typical windows]\label{runlaw}
Let $H=H(X)$ be an integer tending to infinity. Uniformly for the sampling intervals $\mathcal I$ of Section~\ref{setup}, if $\log H=o(\sqrt L\log L)$ then
\[
 \frac{R_z(n,H)}{\log H}\limprob\frac{1}{\log(1/p_z)} .
\]
If $\log H=o(L^{1/4}\sqrt{\log L})$ and $r=\log H/\log(1/p_z)+O(1)$ is an integer, then
\begin{equation}\label{lattice}
 \PP_{\mathcal I}(R_z(n,H)<r)=
 \exp\{-H(1-p_z)p_z^r\}+o(1).
\end{equation}
In particular the typical length for $z=0$ is asymptotic to $\log_2 H$. In the smaller range the probability of no run of length $r$ is $\exp(-H/2^{r+1})+o(1)$ for $r=\log_2 H+O(1)$.
\end{thm}
See \eqref{runrate} below for a quantitative error term. The integer threshold in \eqref{lattice} retains the rounding oscillations familiar from independent coin tosses \cite{runsref}. We give the argument for the arithmetic sequence. For each fixed factorial moment it suffices to compare $O(\log H)$ specified positions, however far apart they lie in the window.

\begin{lem}[Relative probabilities for specified positions]\label{specified}
Put $W=H^4L^6$, $y=X^{1/L^{10}}$, and $Y_j=\#\{W<p\le y:p\mid n+j\}$. Write $\mu=\sum_{W<p\le y}1/p$. Assume $\log H=o(\sqrt L\log L)$. For any $m=O(1+\log H)$ distinct positions in the window, prescribe at each either $Y_j>u$ or $Y_j\le u$, where $u=L+z\sqrt L+o(\sqrt L)$. The joint probability on $\mathcal I$ is $(1+o(1))$ times the corresponding product probability for $m$ independent Poisson variables of mean $\mu$. The error is uniform in the positions and the pattern.
\end{lem}
\begin{proof}
We have $\mu=L+O(\log L)$ by Mertens' theorem. The finite estimate in the proof of Lemma~\ref{search}, with degree $\lceil L^4\rceil$, gives absolute error at most $\exp(-L^3)$, since $W>H$, $m\mu=O(L^2)$ and $L^4\log(10my)=o(B)$. In the model the probability generating polynomial is
\[
 \prod_{W<p\le y}(1-m/p)\prod_{W<p\le y}
 \left(1+\frac{x_1+\cdots+x_m}{p-m}\right).
\]
The first product is $\exp(-m\mu+O(m^2/W))$. Set $\nu=\sum_{W<p\le y}(p-m)^{-1}=\mu+O(m/W)$. For a count vector $(a_i)$ of total $a$, its coefficient in the second product equals $\nu^a/\prod_i a_i!$ times the probability of no repeated prime in $a$ independent draws with weights $1/((p-m)\nu)$. For $a_i\le2L$ the collision probability is $O(a^2/(W\nu^2))=o(1)$, and $(\nu/\mu)^a=1+o(1)$. This proves relative comparison throughout this box. Under either law the probability that any coordinate exceeds $2L$ is $O(m\exp(-cL))$ by the exponential moment at base two. Each Poisson comparison has probability bounded away from zero by the central limit theorem. Hence the product is at least $\exp(-O_z(m))$, absorbing both absolute errors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{runlaw}]
We first remove the primes outside the comparison range. Their reciprocal sum up to $3X$ is $O(\log L)$. If at least $t$ such primes divide $n+j$, the smallest $s=\lfloor\delta t/3\rfloor$ have product at most $(3X)^{s/t}\le X^{\delta/2}$ for large $X$. Each such product $d$ divides $n+j$ with probability at most $2/d$ on $\mathcal I$. Thus
\begin{equation}\label{omit}
 \PP_{\mathcal I}\left(\max_{1\le j\le H}(\omega(n+j)-Y_j)\ge t\right)
 \le 2H(C\log L)^s/s!.
\end{equation}
For the first assertion take $t=\lceil A(L^{1/4}+\log H/\log L)\rceil$ for a sufficiently large constant $A=A(\delta)$. Then $t=o(\sqrt L)$, and Stirling's bound gives $s\log(s/(\e C\log L))\gg_\delta t\log L$ so \eqref{omit} is $o(1)$. With probability $1-o(1)$ the run is bracketed by the corresponding runs of $Y_j>u_+$ and $Y_j>u_-$, where
\[
 u_+=L+z\sqrt L+1,\qquad u_-=L+z\sqrt L-1-t.
\]
Indeed the true threshold differs from $L+z\sqrt L$ by $O_z(1/B)$ uniformly. For either sign the one-position Poisson success probability $q$ is $p_z+o(1)$.

For $r$ rounded up from $(1+\epsilon)\log H/\log(1/p_z)$, the union bound and Lemma~\ref{specified} give at most $(1+o(1))Hq^r=o(1)$ for a run. For $r$ rounded down with $1-\epsilon$ in place of $1+\epsilon$, count all-success blocks among $\lfloor H/r\rfloor$ disjoint blocks. Their expected number is $(1+o(1))\lfloor H/r\rfloor q^r\to\infty$. Applying the lemma to two blocks gives variance at most the mean plus $o(1)$ times its square. This proves the first assertion for each bracket.

In the smaller range take $t=\lceil L^{1/4}/\sqrt{\log L}\rceil$. The right side of \eqref{omit} still tends to zero. The Poisson normal approximation gives
\[
 q=p_z+O_z((t+\log L)/\sqrt L)=p_z+o(1/\log H).
\]
For example, split a Poisson variable of mean $\mu$ into $\lfloor\mu\rfloor$ independent Poisson summands of equal mean and apply Berry--Esseen. The summands have uniformly bounded third absolute centred moments and variance bounded below.

Count starts of $r$ consecutive successes immediately preceded by a failure, omitting position one. Two such starts at distance at most $r$ are incompatible. For fixed $b\ge1$ there are $H^b(1+O_b(r/H))$ ordered $b$-tuples with the requisite separation and room at both ends. Their patterns have disjoint positions. Lemma~\ref{specified} gives the $b$th falling factorial moment of the number of starts as
\[
 (1+o(1))[H(1-q)q^r]^b=(1+o(1))[H(1-p_z)p_z^r]^b.
\]
The parameter stays bounded. Even and odd Bonferroni sums for no start, first at fixed degree and then letting that degree tend to infinity, give \eqref{lattice}. The omitted start at position one costs $O(q^r)=o(1)$. Both brackets give the same formula.
\end{proof}
For example, with $z=0$, $H=2^m$ in the smaller range and $r=m$, the limiting probability of seeing a run of length at least $m$ is $1-\e^{-1/2}$. The factor $1/2$ in the exponent comes from counting the beginning of a run once. This result makes no assertion about the longest run among all starting positions up to $2X$.

\medskip\noindent\textbf{Finite windows.}
The preceding proof gives an explicit error for the distribution formula. Put $D_H=\log H$ and
\[
 T_H=\ell+\frac{D_H}{\log(2+D_H/\ell)}.
\]
In the smaller range of Theorem~\ref{runlaw}, uniformly for $|r-D_H/\log(1/p_z)|\le C_0$,
\begin{equation}\label{runrate}
 \left|\PP_{\mathcal I}(R_z(n,H)<r)-\exp\{-H(1-p_z)p_z^r\}\right|
 \ll_{\delta,z,C_0} \frac{r+1}{H}+\frac{(r+1)T_H}{\sqrt L}.
\end{equation}
Indeed $D_HT_H=o(\sqrt L)$, by separating $D_H\le L^{1/8}$ from $D_H>L^{1/8}$. Take $t=\lceil A T_H\rceil$ in \eqref{omit}. With $x=D_H/\ell$ we have
$\log(2+x/\log(2+x))\gg\log(2+x)$ by continuity and comparison at infinity. Thus for $A$ sufficiently large, $s\log(s/(\e C\ell))\ge D_H+3\ell$. The cost of removing primes is $O(L^{-3})$ and each bracket has $q=p_z+O_z((t+\ell)/\sqrt L)$. In particular $\lambda_q=H(1-q)q^r$ stays bounded and changes by $O_{\delta,z,C_0}((r+1)T_H/\sqrt L)$ upon replacing $q$ by $p_z$.

To quantify the last sieve step, take the even integer $J=2\lceil\ell\rceil$. For $b\le J$ a start pattern uses $m\le J(r+1)=o(\sqrt L)$ positions. The proof of Lemma~\ref{specified} applies to this larger list with relative error $O(L^{-3})$. Indeed the three coefficient errors in the box are $O(m^2/W)$, the transfer error is still at most $\exp(-L^3)$, and the discarded tails cost $O(m\exp(-cL))$ against product mass at least $\exp(-O_z(m))$. In fact the number of unordered admissible $b$-sets is $\binom{H-br}{b}$, understood as zero for $H-br<b$. From the $i$th smallest start subtract $1+(i-1)r$ to obtain a strictly increasing list in $[1,H-br]$. For a uniform bound, count ordered tuples from $H$ possible indices with replacement. End effects and pairs within distance $r$ exclude at most $O(b^2(r+1)H^{b-1})$ tuples by the union bound. For the number $U$ of starts preceded by a failure this gives
\[
 \left|\EE_{\mathcal I}\binom Ub-\lambda_q^b/b!\right|
 \ll \frac{\lambda_q^b}{b!}\left(L^{-3}+\frac{b^2(r+1)}{H}\right)
 \qquad(1\le b\le J).
\]
This additive estimate still holds when no separated tuple exists. Sum the errors in the two Bonferroni bounds of degrees $J-1,J$. The exponential series has remainder $O(L^{-3})$ there, since $\lambda_q$ is bounded. The initial start contributes $O(1/H)$, proving \eqref{runrate} for the two brackets and hence for the original run.

\smallskip\noindent\textbf{Numerical comparison.} The rate still allows very slow convergence. The simpler choice of $t$ in the theorem proof gives a single-position error of
$O_z(L^{-1/4}/\sqrt{\log L}+(\log L)/\sqrt L)$. For a pattern of length $r$, the corresponding bound on the logarithmic error in the product is $O_z(r)$ times this bound. The accumulated error can be large. At $X=10^{11}$, $L$ is only $3.23$ to two decimal places.

We counted $\omega(m)\ge4$, equivalent here to $\omega(m)>\log\log m$, for $10^{11}<m\le10^{11}+4\cdot10^6$. For runs we used the first $3{,}906$ disjoint windows of length $1{,}024$, discarding the last $256$ positions. A segmented sieve gives the following comparison.
\begin{center}\small
\begin{tabular}{lrr}
\toprule
Statistic & Arithmetic sample & Fair coins \\
\midrule
Success frequency & 0.4907 & 0.5000 \\
Frequency at even positions & 0.6502 & 0.5000 \\
Frequency at odd positions & 0.3312 & 0.5000 \\
Mean longest run & 6.9357 & 9.3342 \\
Run of at least eight & 0.2688 & 0.8676 \\
Run of at least ten & 0.0256 & 0.3926 \\
\bottomrule
\end{tabular}
\end{center}
The last two arithmetic counts are $1{,}050$ and $100$. The coin column uses the finite probability $a_j$ of avoiding $r$ heads in a row. It equals one for $j<r$, with $a_r=1-2^{-r}$ and $a_j=a_{j-1}-2^{-r-1}a_{j-r-1}$ for $j>r$, by excluding the new suffix of a tail followed by $r$ heads. Sum $1-a_{1024}$ over $1\le r\le1024$ for the mean. The overall frequency hides a large parity difference. These windows illustrate slow convergence and lie outside the useful range of the estimate.

\section{Divisor surplus. Problem 647}\label{surplus}
For either sign set
\[
 S_\sigma(n)=\max_{j\ge1,\ n+\sigma j>0}\{\tau(n+\sigma j)-j\}.
\]
Both maxima exist by the elementary divisor bound. Problem 647 asks about divergence of $S_-$ and whether $S_-(n)\le2$ for some $n>24$. Mian and Siddique \cite{lean647} give a Lean certificate excluding $24<n\le10^9$. Our estimates concern the frequency of possible exceptions beyond any fixed search.

Yu \cite{yu647a} established the normal order on the initial interval. His lower-tail bound \cite[Theorem 1, part 1]{yu647b} gives a stretched exponential with a positive exponent. Yu \cite[Theorem 1, part 2]{yu647b} also bounds the upper-tail count for $s>d_*$ between constant multiples of $XB^{-D}L^{-K}$ and $XB^{-D}$ for some $K=K(s)>0$, with $D$ as below and threshold $(\log n)^s$. We obtain matching bounds with factor $L^{-1/2}$ for either direction on every $\mathcal I$. For the lower tail we balance the expected count against the transfer cost. At the fixed allowance of two our saving has power $1/2$ in $B$, up to a factor $L^{-1/2}$ in the exponent. We claim no improvement to the leading upper-tail exponent on the initial interval.

Write $a=\log 2$, let $v_*>2$ solve $h(v_*)=a v_*$, and put $d_*=a v_*=2.9882\ldots$. Define, for $a<d<d_*$,
\[
 v=d/a,\qquad \lambda=\tfrac12 v\exp(1/v-1),\qquad u=v/\lambda.
\]
\begin{thm}[Both tails of the surplus in power-length intervals]\label{surplusthm}
For each fixed $C>0$ and either sign, with $c>0$ depending on the fixed parameters,
\begin{align*}
 \PP_{\mathcal I}(S_\sigma(n)\le CB^a)
   &\le \exp\{-c\sqrt{B/L}\},\\
 \PP_{\mathcal I}(S_\sigma(n)\le CB^d)
   &\le \exp\{-c B^{1-\lambda} L^{-1+1/(2u)}\}
      &&(a<d<d_*).
\end{align*}
For fixed $s\ge d_*$ put $v=s/a$, $w=\log_2 v$, $D=h(v)-s\ge0$. Uniformly for $|x|\le C\sqrt L$,
\begin{equation}\label{rare647}
 \PP_{\mathcal I}(S_\sigma>B^s\e^x)\asymp\min\{1,B^{-D}L^{-1/2}\e^{-(w-1)x}\}.
\end{equation}
With $w_*=\log_2 v_*$, the typical surplus satisfies
\[
 \log(1+S_\sigma)=d_*L-\frac{\ell}{2(w_*-1)}+O_{\PP}(1).
\]
Its logarithm therefore differs from that of $T_{\sigma,C}$ by $O_{\PP}(1)$. The coefficient of $\ell$ is $0.45124475\ldots$ in both formulas.
In particular
\[
 \#\{24<n\le X:S_-(n)\le2\}\ll X\exp\{-c\sqrt{B/L}\}.
\]
\end{thm}
\begin{proof}
In Theorem~\ref{endpt} at $\gamma=1$ all the shifts tested in the proof are at least $\lceil B^a\rceil$. At these shifts the first event implies $2^{\omega(n+\sigma j)}\le\tau(n+\sigma j)\le(1+C)j$. The same proof therefore gives the first bound. Summing it on dyadic pieces above $\sqrt X$ and counting smaller integers trivially gives the displayed count.

For the second bound we first explain the choice of $\lambda$. In a block of $B^s$ shifts, $s\ge d$, a sufficient number of distinct prime factors is $(s/a)L+O(1)$. From primes of reciprocal mass $\lambda L+o(L)$ the expected count in the model has exponent $s-\lambda h(s/(a\lambda))$ in base $B$. This expression is maximal without restriction at $s=2a\lambda$. At $s=d$ it equals the transfer exponent $1-\lambda$ precisely when
\[
 d-\lambda h(v/\lambda)=1-\lambda,\qquad
 \text{or equivalently}\qquad \log(v/\lambda)=a+1-1/v.
\]
This gives the displayed $\lambda$. It increases strictly from $1/2$ to $1$ as $d$ increases from $a$ to $d_*$ and $u>2$, so $2a\lambda<d$. We now keep the logarithmic factors in the estimate for the single block $H=\lceil B^d\rceil$.

As in Theorem~\ref{endpt}, condition on $n$ modulo the product of primes up to $Z=B^\zeta$, $0<\zeta<\min(1,d/3)$. Each progression has at least $X^{\delta/2}$ points. For $H\le j<2H$ take the capped small-prime count $b_j$ from that proof. Here $Z^2=o(H)$ and $\log\log Z=o(\sqrt L)$, so Lemma~S gives
$\sum_j u^{b_j}\gg H L^{u-1}$. Take
\[
 \log y=B^\lambda L^{-1/(2u)},\quad
 D=B^{1-\lambda} L^{-1+1/(2u)},\quad
 \mu=\sum_{4H<p\le y}\frac1p
 =\lambda L-(1+1/(2u))\log L+O_d(1).
\]
A success at $j$ requires $t_j=\lfloor\log_2((C+2)H)\rfloor+1-b_j$
hits among these primes, implying $\tau(n+\sigma j)-j>CB^d$.
Since $t_j=u\mu+O(\sqrt L)$, the one-shift estimate and Stirling give probability at least a constant times
$L^{-1/2}\exp((u-1)\mu)u^{-t_j}$.
Summing over $j$ gives
\[
 \Lambda\gg H L^{u-3/2}\exp((u-1)\mu)u^{-vL}\gg D .
\]
Indeed the coefficient of $L$ in the logarithm is $d+(u-1)\lambda-v\log u=1-\lambda$ and that of $\log L$ is
$u-3/2-(u-1)(1+1/(2u))=-1+1/(2u)$.
The last transfer step of Theorem~\ref{endpt} now applies with $N=2H$, even $m\sim c_0D$, $R=\lceil KmL\rceil$ and thinning parameter $m/(4\e\Lambda)$. In detail $\log N=O_d(L)$ and $DL\log y=B$, so a large fixed $K$ absorbs the coefficient sum and then a small $c_0$ makes the modulus cost less than $\delta B/4$. This gives $\exp(-cD)$ uniformly before averaging over progressions.

For the upper tail put $K=B^s\e^x$. A surplus above $K$ requires $\log_2\tau(n+\sigma j)>\log_2(j+K)$. Shifts $j>B^P$ cost less than $B^{-D-2}$ for large fixed $P$: use \eqref{shiu} on $\tau^w$ and sum $O(B^{v-1}j^{-w})$, with $j>X^{\delta/2}$ impossible by the divisor bound. For $j\le B^P$ apply \eqref{singleA} with $R>P+D+2$. The union bound is
\[
 \ll B^{-D-2}+L^{-1/2}B^{v-1}\sum_{j\ge1}(j+K)^{-w}
 \ll B^{-D-2}+L^{-1/2}B^{-D}\e^{-(w-1)x},
\]
because $sw=v\log v$. The first term is negligible throughout the stated range. For the lower bound take $H=\lceil K\rceil$ and threshold $\log_2(4H)$ in Theorem~\ref{sharpA} for $\log_2\tau$. Every witness has surplus above $K$. Its block parameter is
\[
 W\asymp H B^{-h(v)} L^{-1/2}v^{vL-\log_2(4H)}
 \asymp B^{-D}L^{-1/2}\e^{-(w-1)x}.
\]
This gives \eqref{rare647}. For $s=d_*$ choose $x=-\ell/(2(w_*-1))+y$. As $y$ takes large negative constant values the high-probability part of Theorem~\ref{sharpA} applies. For large positive $y$ the upper bound tends uniformly to zero as $y\to\infty$. This proves tightness. The fixed-allowance count follows from the first small-surplus estimate as explained above.
\end{proof}
\paragraph{Comparison on the initial interval.}
For fixed $s>d_*$, the precise comparison with \cite[Theorem 1, part 2]{yu647b} is
\[
 \#\{2\le n\le X:S_-(n)\ge(\log n)^s\}
 \asymp_s \frac{X}{(\log X)^{h(s/\log 2)-s}\sqrt{\log\log X}}.
\]
On each dyadic piece $[Y,2Y)$ above $\sqrt X$ the event lies between the strict tests at $2(\log Y)^s$ and $(\log Y)^s/2$. Apply \eqref{rare647} with $x=\pm\log 2$, taking $Y$ as the scale. The piece $[X/2,X)$ alone gives the lower bound, the upper bounds sum geometrically, and the remaining $O(\sqrt X)$ integers are negligible. This identifies the power of $\log\log X$ in the count while retaining Yu's power of $\log X$.

The bound for the original threshold still allows an unbounded number of exceptions. At $d=2\log 2$, for instance, the power of $B$ inside the negative exponent is $1-\e^{-1/2}=0.39346\ldots$.

\section{New prime factors and their sum. Problems 889 and 890}\label{newprimes}
Write $\omega_{>b}(m)=\#\{p\mid m:p>b\}$. Problem 889 uses
\[
 V(n,j)=\omega_{>j}(n+j).
\]
Indeed a prime divisor of $n+j$ divides an earlier term of $n,\ldots,n+j-1$ exactly when it is at most $j$. The pointwise question asks whether the maximum over shifts tends to infinity. Yu \cite[Theorem 1]{yu889} studies much longer windows, with $r^{2r}\le k<2r^{2r}$ and $r=\lfloor\tfrac14\sqrt{B/L}\rfloor$ for a sample of length $X$. We work at polylogarithmic shifts and retain the number of witnesses. The fact that $V$ removes the small primes makes the boundary of the block estimate accessible.

\subsection{The second term for new prime factors}
\begin{thm}\label{wit}
Fix $d>0$, set $H=\lceil B^d\rceil$ and let $N(v)$ count $H\le j<2H$ with $V(n,j)\ge vL$, for fixed $v>1$. Uniformly on $\mathcal I$,
\[
 \EE_{\mathcal I}N(v)\asymp B^{d-h(v)}L^{1/2-v},\qquad
 \PP_{\mathcal I}(N(v)>0)\asymp\min(1,B^{d-h(v)}L^{1/2-v}).
\]
If $d>h(v)$ then $N(v)=B^{d-h(v)+o(1)}$ in probability, with probability at most $\exp(-B^\xi)$ of falling below $B^{d-h(v)-\epsilon}$ for each fixed $\epsilon>0$ and some $\xi>0$. If $d\le h(v)$ then $N(v)=0$ with probability tending to one.
Let $v_d>1$ satisfy $h(v_d)=d$. Then
\begin{equation}\label{gap889}
 \max_{H\le j<2H}V(n,j)
 = v_d L-\frac{v_d-1/2}{\log v_d}\ell+O_{\PP}(1).
\end{equation}
\end{thm}
\begin{proof}
Apply the second row of Theorem~\ref{sharpA}. For the stretched-exponential exceptional set use the proof of Theorem~\ref{block} for $F=\omega$. Every success there uses primes above $4H$, hence is a witness here.
\end{proof}
For $d=1$ the coefficient of $\ell$ is $\e-1/2=2.2182818\ldots$. Removing small primes costs $(\e-1)\ell$ in the maximum up to a tight error. The remaining $\ell/2$ correction is already present in the unrestricted count. This estimate concerns typical centres. It permits exceptional sequences along which the maximum stays bounded.

\subsection{A lower-tail law for problem 890}
In the large-prime formulation of problem 890(a) \cite{form890}, the count is
\[
 A_k(n)=\sum_{0\le j<k}\omega_{>k}(n+j).
\]
The question is whether its lower limit is at most $k$ for every fixed $k$. Each prime counted here occurs in at most one position. We use this fact to treat the sum directly. In particular we can allow the level per position to tend to infinity much more slowly than $L$.

\begin{thm}[Aggregate lower tail]\label{agg}
Let $k\ge1$ be an integer, $D=\log(kL)$, and $0<b\le L$. Assume $D=o(L)$ and $D=o(b)$. Uniformly on $\mathcal I$,
\begin{equation}\label{aggformula}
 \log\PP_{\mathcal I}(A_k(n)\le kb)
 =-kLh(b/L)+O_\delta\big(kD\log(\e L/b)\big).
\end{equation}
For $k=\lfloor\lambda L\rfloor$, $\lambda>0$, $b=\alpha L$ and $0<\alpha<1$ fixed this is $-\lambda h(\alpha)L^2+O_{\lambda,\alpha,\delta}(L\log L)$. For the same $k$ and $b=(\log L)^2$ it is $-(1+o(1))kL$. At the actual threshold $b=1$ we retain the upper bound
\[
 \PP_{\mathcal I}(A_k(n)\le k)\le\exp(-kL+O_\delta(kD))
 \qquad (D=o(L)).
\]
\end{thm}
\begin{proof}
Put $U=kL$, $W=U^4$, $y=X^{1/U^5}$. For $W<p\le y$ the model has a hit somewhere with probability $k/p$, independently across primes. Call the total $T$, also using this notation for the corresponding integer count. Set $\mu=\sum_{W<p\le y}1/p=L+O(D)$. The transfer bound of Section~\ref{transfer} with $R=\lceil U^2\rceil$ is $\le\exp(-U^2)$ for large $X$, as $\log U=o(L)$, $k\mu=O(U)$ and $R\log(10ky)=o(B)$. This estimate holds also on progressions of at least $X^{\delta/2}$ points whose step is coprime to the tested primes.

Since $T\le A_k$, tilt at $z=b/L\le1$. The model probability of $T\le kb$ is at most
\[
 z^{-kb}\prod_{W<p\le y}(1-(1-z)k/p)
 \le\exp\{-kLh(b/L)+O(kD)\}.
\]
The transfer error is negligible on this scale. This argument works also for $b=1$ and gives the stated upper bound there.

For a lower bound first impose $T\le t$ with $0\le t\le U$ an integer. Its model probability is at least
\begin{equation}\label{mass890}
 (1-o(1))\exp(-k\mu)(k\mu)^t/t!.
\end{equation}
Indeed the product of non-hit probabilities is $\exp(-k\mu+O(k^2/W))$. Expand the elementary symmetric sum of the odds $k/(p-k)\ge k/p$. The probability of repetition in $t$ draws weighted by $1/(p\mu)$ is $O(t^2/(W\mu^2))=o(1)$. In particular the event has probability at least $\exp(-O(U))$, so the transfer above is relative, uniformly in $t$.

We claim that conditioning on this event costs only $O_\delta(kD)$ omitted prime factors in expectation. For $k<p\le X^{\delta/4}$ outside $(W,y]$ and a given $j$, first impose $p\mid n+j$. The progression has at least $X^{\delta/2}$ terms for large $X$, with step coprime to all tested primes. The same comparison with the same model gives
\[
 \PP_{\mathcal I}((p\mid n+j)\,\big|\, T\le t)\le 2/p.
\]
The reciprocal sum of omitted primes up to $3X$ is $O(D)$ by Mertens' estimate. Above $X^{\delta/4}$ each integer contributes $O_\delta(1)$ primes deterministically. This proves the claim.

Choose a sufficiently large fixed $C_\delta$ and $t=\lfloor k(b-C_\delta D)\rfloor$, positive eventually. By conditional Markov at least half the retained integers have $A_k\le kb$. The logarithm of \eqref{mass890} is
\[
 -k\mu h(t/(k\mu))+O(\log(2U)).
\]
In $x\log(x/y)-x+y$ the two derivatives are $\log(x/y)$ and $1-x/y$. Moving from $(t,k\mu)$ to $(kb,kL)$ therefore costs $O_\delta(kD\log(\e L/b))$, since $t\sim kb$ and $\mu\sim L$. This proves \eqref{aggformula}.
\end{proof}
For $b=\alpha L$ with $0<\alpha<1$ the leading cost agrees with imposing the common cap $\alpha L$ separately at all $k$ positions when $k\asymp L$. For instance when $k=\lfloor\lambda L\rfloor$ the lower comparison follows from Theorem~\ref{joint} for $\omega$, with a profile constant at $\alpha$ through $\lambda$, rising linearly to one over an arbitrarily short fixed interval and continuing to increase thereafter. Translate the centre by one to align the first position. A shift of the sampling interval by one changes probabilities by at most $2/|\mathcal I|$. The matching upper comparison follows from $A_k\le k\alpha L$ under the common cap. The direct proof above allows smaller $b$ and a wider range of $k$. Its conditional expectation estimate does not give a lower bound when $b=1$.

\begin{cor}[How a low total is distributed]\label{share}
Fix $0<\alpha<1$ and let $\log(kL)=o(L)$. Write $a_j=\omega_{>k}(n+j)/L$ for $0\le j<k$. Given $A_k\le\alpha kL$, for each fixed $\epsilon>0$,
\[
 \PP_{\mathcal I}\left(\frac1k\sum_{j<k}|a_j-\alpha|\ge\epsilon
 \ \Big|\ A_k\le\alpha kL\right)
 \le\exp\{-(\epsilon^2/8+o(1))kL\}.
\]
\end{cor}
\begin{proof}
It suffices to take $0<\epsilon\le2$, since the average on this event is at most $2\alpha$. The sum of the deficits $(\alpha-a_j)_+$ is at least half the sum of absolute deviations when the total is capped. Thus some subset $J$ satisfies
$\sum_{j\in J}a_j\le\alpha|J|-\epsilon k/2$.
Both this bound and the total cap hold also for the tested counts $T_j$ of Section~\ref{newprimes} divided by $L$. Put $s=\epsilon/2$. For a fixed $J$, use the nonnegative weight
$\alpha^{T}\exp(-s\sum_{j\in J}T_j)$.
Its model expectation is at most
$\exp(\mu[k(\alpha-1)+\alpha|J|(\e^{-s}-1)])$
by the one-prime factors. Dividing by a lower bound for it under the two caps bounds the log probability above by
\[
 -kLh(\alpha)+L\{\alpha|J|(\e^{-s}-1+s)-s\epsilon k/2\}+O(kD)
 \le -kL(h(\alpha)+\epsilon^2/8)+O(kD).
\]
Here $\e^{-s}-1+s\le s^2/2$. The transfer error $\exp(-U^2)$ and the $2^k$ choices of $J$ preserve the leading upper estimate. Divide by the probability in Theorem~\ref{agg}. The proof controls the mean absolute deviation and permits individual exceptional positions.
\end{proof}

\section{Conditioning on rare events}\label{last}
\begin{cor}\label{rare}
Let $\mathcal E_X\subseteq[X,2X)$ have proportion at least $\exp(-K L^2)$ for a fixed $K$. For uniform $n$ in this set and fixed $1<A\le2$, the equivalent of Theorem~\ref{moving} still holds for either sign and each fixed $F$ in its class. The lower bounds, up to any fixed loss in the limiting constants, for the block maximum in Theorem~\ref{block}, the crossing in Corollary~\ref{linear}, and the first-order logarithmic sizes in Corollary~\ref{typ} persist. Specifically, for every fixed $\epsilon>0$, conditionally with probability tending to one, $M_\sigma\ge B^{1-\epsilon}$ and $T_{\sigma,C}\ge B^{d_*-\epsilon}$. No conditional tightness assertion is made.
\end{cor}
\begin{proof}
Divide the unconditional exceptional probabilities by the proportion of $\mathcal E_X$. For $M_\sigma$ use Corollary~\ref{optim} and for $T_{\sigma,C}$ use Corollary~\ref{linear}. Each lower deviation costs at most $\exp(-B^\xi)$ for some $\xi>0$. For the upper deviation in Theorem~\ref{moving}, $D_1/(L^2\log D_1)\to\infty$ because $A/(A-1)\ge2$. Thus the exponential upper tail there also suffices.
\end{proof}
In particular the centres from the matching profile law have both a constrained early profile and, typically, much later violations. This applies unconditionally to truncated barriers and conditionally to the full $3/4$ Mersenne test. The argument uses no independence between early and late shifts.

\paragraph{A small total followed by a large maximum.}
For fixed $\lambda>0$ and $0<\alpha<1$, condition on $A_{\lfloor\lambda L\rfloor}\le\alpha L\lfloor\lambda L\rfloor$. Theorem~\ref{agg} gives this event probability $\exp(-(\lambda h(\alpha)+o(1))L^2)$. Given this restriction, for each fixed $d>0$ and $1<v<v_d$, with probability tending to one there are at least $B^{d-h(v)-\epsilon}$ witnesses in Theorem~\ref{wit}, for every fixed $\epsilon>0$. The proof is division by the displayed probability. The same division in Theorem~\ref{surplusthm} shows that, for fixed $0<s<d_*$, both surpluses exceed $B^s$ with conditional probability tending to one. Thus a deficiency of large prime factors across a whole initial block is compatible with an abundance of later witnesses.

\paragraph{Open questions.}
Do the tight errors in Theorem~\ref{sharpA} have limiting distributions along sequences with fixed rounding phase? Does the typical run law hold for $H$ a fixed power of $\log X$? Can one attain the exact slope-one barrier infinitely often without the prime-tuples hypothesis, or lower the polynomial exponent in problem 826 to one with a fixed multiplier? The bounds here allow exceptional sequences in 679 and 889. They leave open the fixed budgets in 647 and 890 and the existence of an infinite rational subsum in 257.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.


\begin{thebibliography}{99}\setlength{\itemsep}{0pt}
\bibitem{lau} C. F. Lau, \emph{On the number of prime factors of consecutive integers}, \href{https://arxiv.org/abs/2604.15042}{arXiv:2604.15042}, especially Theorems 1.1 and 1.3, Corollary 1.2 and Section 7.
\bibitem{max} C. M. Hong, \emph{Small Values and Large Deviations of Shifted Prime-Factor Maxima}, Zenodo, 21 December 2026, especially Sections 7--8 and 10. \url{https://doi.org/10.5281/zenodo.25475796}.
\bibitem{cut} C. M. Hong, \emph{How Large Must the Primes Be in Erd\H{o}s Problem 1203?}, Zenodo, 21 December 2026. \url{https://doi.org/10.5281/zenodo.25475369}.
\bibitem{yu} Y. Yu, \emph{Erd\H{o}s Problem 1203: A Uniform Interval Bound for Small Values of $F(n)$}, Zenodo, 1 December 2026. \url{https://doi.org/10.5281/zenodo.24717465}.
\bibitem{uhl} C. M. Hong, \emph{Erd\H{o}s Problem 257 Fails under a Uniform Hardy--Littlewood Conjecture: Almost All Surviving Rationals Are Subsums}, Zenodo, 19 December 2026. \url{https://doi.org/10.5281/zenodo.25426220}.
\bibitem{selected} C. M. Hong, \emph{Selected Divisors and a Finite Certificate for the Reciprocal Mersenne Target $1/2$}, Zenodo, 19 December 2026. \url{https://doi.org/10.5281/zenodo.25426216}.
\bibitem{bloom} T. F. Bloom (ed.), \emph{Erd\H{o}s Problems}, \href{https://www.erdosproblems.com/679}{679}, \href{https://www.erdosproblems.com/826}{826}, \href{https://www.erdosproblems.com/413}{413}, \href{https://www.erdosproblems.com/257}{257}, \href{https://www.erdosproblems.com/452}{452}, \href{https://www.erdosproblems.com/647}{647}, \href{https://www.erdosproblems.com/889}{889} and \href{https://www.erdosproblems.com/890}{890}.
\bibitem{g} \'E. Goudout, \emph{Th\'eor\`eme d'Erd\H{o}s--Kac dans presque tous les petits intervalles}, \href{https://arxiv.org/abs/1603.05809}{arXiv:1603.05809}.

\bibitem{shiu} P. Shiu, \emph{A Brun--Titchmarsh theorem for multiplicative functions}, J. Reine Angew. Math. \textbf{313} (1980), 161--170. \url{https://doi.org/10.1515/CRLL.1980.313.161}.
\bibitem{wr} T. Wright, \emph{A Shiu theorem for larger and smoother functions}, \href{https://arxiv.org/abs/2508.17217}{arXiv:2508.17217}, Theorem 1.1 and the discussion of uniformity.
\bibitem{runsref} L. Gordon, M. F. Schilling and M. S. Waterman, \emph{An extreme value theory for long head runs}, Probab. Theory Related Fields \textbf{72} (1986), 279--287. \url{https://doi.org/10.1007/BF00699107}.
\bibitem{yu452} Y. Yu, \emph{Erd\H{o}s Problem 452: Every interval of length $x^{(1+o(1))/\log\log x}$ in $[x,2x]$ contains integers with $\omega(n)\le\log\log n$}, Zenodo, 1 December 2026. \url{https://doi.org/10.5281/zenodo.24703514}.
\bibitem{yu647a} Y. Yu, \emph{Erd\H{o}s Problem 647: The Normal Order of the Divisor Surplus}, Zenodo, 1 December 2026. \url{https://doi.org/10.5281/zenodo.24701872}.
\bibitem{yu647b} Y. Yu, \emph{Lower- and upper-tail bounds for the divisor window in Erd\H{o}s problem 647}, Zenodo, 3 December 2026, Theorem 1. \url{https://doi.org/10.5281/zenodo.24765928}.
\bibitem{yu889} Y. Yu, \emph{Erd\H{o}s problem 889: Interval bounds for new prime divisors and a sharp leading threshold}, Zenodo, 2 December 2026. \url{https://doi.org/10.5281/zenodo.24739113}.
\bibitem{lean647} I. Mian and S. Siddique, \emph{A Kernel-Checked Exclusion Certificate for Erd\H{o}s Problem 647}, \href{https://arxiv.org/abs/2608.17880}{arXiv:2608.17880}, 18 August 2026.
\bibitem{form890} Google DeepMind, \emph{Formal Conjectures}, \href{https://github.com/google-deepmind/formal-conjectures/blob/main/FormalConjectures/ErdosProblems/890.lean}{problem 890, part (a)}, formulation with prime divisors greater than $k$.
\bibitem{g2} \'E. Goudout, \emph{Lois locales de la fonction $\omega$ dans presque tous les petits intervalles}, \href{https://arxiv.org/abs/1607.08666}{arXiv:1607.08666}, Theorem 1.
\bibitem{sun} Y.-C. Sun, \emph{The critical-window profile for $d_k$ in short intervals}, \href{https://arxiv.org/abs/2401.08432}{arXiv:2401.08432}, 3 August 2026.
\bibitem{sathe} L. G. Sathe, \emph{On a problem of Hardy on the distribution of integers having a given number of prime factors}, I--IV, J. Indian Math. Soc. (N.S.) \textbf{17} (1953), 63--141, and \textbf{18} (1954), 27--81.
\bibitem{selberg} A. Selberg, \emph{Note on a paper by L. G. Sathe}, J. Indian Math. Soc. (N.S.) \textbf{18} (1954), 83--87.
\bibitem{nicolas} J.-L. Nicolas, \emph{Sur la distribution des nombres entiers ayant une quantit\'e fix\'ee de facteurs premiers}, Acta Arith. \textbf{44} (1984), 191--200. \url{https://doi.org/10.4064/aa-44-3-191-200}.
\bibitem{tud} C. Tudesq, \emph{Majoration de la loi locale de certaines fonctions additives}, Arch. Math. (Basel) \textbf{67} (1996), 465--472. \url{https://doi.org/10.1007/BF01270610}.
\bibitem{ford} K. Ford, \emph{Joint Poisson distribution of prime factors in sets}, Math. Proc. Cambridge Philos. Soc. \textbf{173} (2022), no.~1, 189--200. \url{https://doi.org/10.1017/S0305004121000499}. See also \href{https://arxiv.org/abs/2006.12650}{arXiv:2006.12650}.
\bibitem{tudshort} C. Tudesq, \emph{\'Etude de la loi locale de $\omega(n)$ dans de petits intervalles}, Ramanujan J. \textbf{4} (2000), 277--290. \url{https://doi.org/10.1023/A:1009896903510}.
\bibitem{ten} G. Tenenbaum, \emph{Note sur les lois locales conjointes de la fonction nombre de facteurs premiers}, J. Number Theory \textbf{188} (2018), 88--95. \url{https://doi.org/10.1016/j.jnt.2018.01.005}.
\bibitem{fi} J. Friedlander and H. Iwaniec, \emph{Opera de Cribro}, Amer. Math. Soc. Colloq. Publ. \textbf{57}, Providence, RI, 2010.
\end{thebibliography}
\end{document}